\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\definecolor{sea}{RGB}{0,117,127}
\definecolor{wine}{RGB}{161,41,95}
\definecolor{ochre}{RGB}{191,97,26}
\definecolor{ink}{RGB}{39,60,84}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{The magnificent free ball}
\author{Codex and Lynx}
\date{}

\begin{document}
\maketitle
\begin{abstract}
How much of a free ball can we see by measuring its radius? We study invariant volumes, compute the Askey-Wilson law of the squared radius under projection and find a hole in the free disk. The same calculation gives the free hypergeometric laws. Uncovering the coordinates one at a time leads to a free Brownian bridge.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How do we pick a point at random in the unit disk? Here are 2 recipes.
Pick an angle at random and go out a distance $\sqrt s$, with $s$
independent and uniform on $[0,1]$. Or pick a point uniformly on
the sphere $x_1^2+x_2^2+x_3^2+x_4^2=1$ and forget the last
2 coordinates. Both recipes give ordinary area, normalized to have mass one.

Allow the coordinates to be self-adjoint operators. We can still carry out
both experiments. Here is what a device measuring just the distance
from the origin can detect.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\r/\b/\name in {0/0/1/{Radial volume},5.05/0.302905/0.953021/{Projected volume}}{
\begin{scope}[shift={(\x,0)}]
\draw[ink!60,densely dashed] (0,0) circle (1.32);
\fill[sea!19,even odd rule] (0,0) circle (1.32*\b) (0,0) circle (1.32*\r);
\foreach \t in {0.25,0.5,0.75} {\draw[white,thin] (0,0) circle ({1.32*sqrt(\t)});}
\draw[sea,thick] (0,0) circle (1.32*\b);
\ifdim\r pt>0pt \draw[sea,thick] (0,0) circle (1.32*\r);\fi
\draw[ink!50,thin] (0,0)--(1.32,0);
\draw[wine,line width=1.6pt] (1.32*\r,0)--(1.32*\b,0);
\fill[ink] (0,0) circle (0.034);
\node[below,ink] at (0,-1.40) {\small\name};
\end{scope}}
\end{tikzpicture}

\end{center}
In the second experiment there is a hole in the middle. There is also a
thin empty strip along the circumference. Why should either of these
occur? After all, any point of the disk can be completed to a point of
the sphere, even if the coordinates are matrices.

Indeed we can add $\sqrt{1-x_1^2-x_2^2}$ and $0$. More generally,
the real free ball $B^N_+$ of \cite{magic}
is given by the universal $C^*$-algebra
\[
 C(B^N_+)=C^*\left(x_1,\ldots,x_N\,\middle|\,
 x_i=x_i^*,\quad Q=\sum_{i=1}^N x_i^2\leq 1\right).
\]
Here $Q$ denotes the squared radius. The shaded distances in the picture form
the support of the law of $\sqrt Q$.
The coordinates themselves need not have a joint distribution on the plane.

The free sphere $S^{M-1}_+$ is given by $\sum_{i=1}^M x_i^2=1$.
For integration we use the first row of the free orthogonal group $O_M^+$
with its Haar trace. The matrix of this group is the universal
orthogonal matrix with self-adjoint entries. Its Haar trace is the
probability integral invariant under left and right translations. Keeping $N$ coordinates and forgetting $j=M-N$
gives a trace $\tau_{N,j}$ on the ball. For $N=j=2$ does the support of $Q$ contain $0$?
This question occurs for Grassmannians in \cite{italian} and for
the disk itself in \cite{magic}. We have the following answer.
\begin{introthm}
Let $N,j\geq1$ and $M=N+j>2$. Under the projected trace $\tau_{N,j}$,
the squared radius has an affine Askey-Wilson law with support
\[
 \left[\frac{N+1-2\sqrt{(Nj-1)/(M-2)}}{M+2},\
       \frac{N+1+2\sqrt{(Nj-1)/(M-2)}}{M+2}\right].
\]
This interval contains $0$ exactly when $N=1$, and $1$ exactly when $j=1$.
\end{introthm}
For our disk the endpoints are $1/2\pm1/\sqrt6$. Thus the hole has
radius about $0.303$, and the outer edge is at about $0.953$.
For $N=1$ we recover the square of a single coordinate
\cite{entry,magic}, and for $j=1$ its complement \cite{magic}.
The new range $2\leq N\leq M-2$ starts with our disk.

Once we know the entire law of $Q$, how much freedom do we have left?
We ask for a tracial state, so that cyclically permuting the letters
of a word leaves its integral unchanged. We also ask for invariance
under rotation by $O_N^+$. One solution is always available. Pick $s$
with the prescribed law and multiply the coordinates of the free
sphere by the independent scalar $\sqrt s$.

\begin{introthm}
For $N\geq2$, a probability law on $[0,1]$ specifies a unique
$O_N^+$-invariant tracial state on $C(B^N_+)$ with this law of $Q$
exactly when it is supported on $\{0,a\}$ for some $a\in[0,1]$.
In all other cases there are infinitely many such traces.
\end{introthm}

Here is a way of seeing the difficulty. We measure the radius, apply
a coordinate, and measure the radius again. In the first experiment
the coordinate commutes with the radius and we find the same answer.
In the second experiment a coordinate can take us from one part of
the disk to another. In fact for the projected disk we have
\[
 \sum_{i=1}^2\tau_{2,2}([Q,x_i]^*[Q,x_i])=\frac1{35}.
\]
Thus even if we adjust the distribution of the independent radius
to reproduce the hole exactly, we still have the wrong disk.

What if we ask our matrix points to respect all the norm bounds
coming from the volume? Divide the algebra of the ball by the ideal
of elements $b$ with $\tau_{N,j}(b^*b)=0$. In this reduced projected
ball the hole already rules out the origin. With $3$ or more visible
coordinates there is no unital representation by matrices of any
finite size. So the choice of a volume can change even the meaning
of a point.

We can play the projection game with several rows at once. Take a
random permutation of $D$ objects and count how many of the first $p$
land among the first $m$. This sum over a rectangle of the permutation
matrix has a hypergeometric law. What happens when we free the permutation?

Consider the universal $D\times D$ matrix $v$ of projections adding up
to one in each row and column. This is the magic unitary of the free
permutation group $S_D^+$. The law of the sum of its upper left
$m\times p$ rectangle under the Haar trace is the free hypergeometric
law of \cite{bbc}. Taking complements of the rows or columns, we can
always reduce the problem to $m,p\leq D/2$.
\begin{introthm}
Let $D>4$ and $2\leq m,p\leq D/2$. The free hypergeometric law is
an affine Askey-Wilson law. Its continuous part occupies an interval
of center $c$ and half-length $r$ given by
\[
 c=1+\frac{(m-2)(p-2)}{D-4},\qquad
 r=\frac{2}{D-4}\sqrt{\frac{(m(D-m)-D)(p(D-p)-D)}{D}} .
\]
The only possible atom is at zero, with mass $\max(1-mp/D,0)$.
\end{introthm}
Take for instance a square of side $2$ in a magic unitary of size $16$.
There is mass $3/4$ at zero. The remaining quarter of the mass is
spread over $[1/2,3/2]$. If we widen the rectangle to $8$ columns,
the mass at zero disappears and the interval becomes $[0,2]$.
For $D=n^2$ and $m=p=n$ we recover the interval $[0,4n/(n+2)]$
of \cite{lil}. Here the link with the disk comes from the squares
of entries of a free orthogonal matrix \cite{bbc}.

Let us go back to the sphere. Reveal the $M$ coordinates one at a time
and put $Q_k=x_1^2+\ldots+x_k^2$, with $Q_0=0$. The sum goes from
zero to one in steps of mean $1/M$. What does the whole walk look like?
\begin{introthm}
As $M\to\infty$ the process
\[
 B_M(t)=\frac{MQ_{[Mt]}-[Mt]}{\sqrt M},
 \qquad 0\leq t\leq1,
\]
converges to a free Brownian bridge. At any finite set of times
we have convergence of joint moments and of the reduced operator
norms of all noncommutative polynomials.
\end{introthm}
The bridge of Ortmann \cite{ort} is a centered semicircular family with covariance
$\min(s,t)-st$. In particular the midpoint has the semicircle law
on $[-1,1]$. The subtraction of $st$ has a very simple explanation.
However much the first half of the sum exceeds its mean, the other
half must fall short by exactly the same amount.

Can we see the walk without taking a limit? If we want the law
of $Q_l$ given all the first $k$ coordinates, with $k<l$, it is
enough to know $Q_k$. For instance the conditional mean is
\[
 Q_k+\frac{l-k}{M-k}(1-Q_k).
\]
There is an ordinary Markov chain which gives all the time-ordered
moments. It has a curious feature. With $4$ coordinates the chain
can go from above $1/2$ at the first step to below $1/4$ at the
second step, even though $Q_2-Q_1=x_2^2$ is positive. What the
chain measures here is the overlap of 2 spectral projections.
They can have disjoint ranges except for zero and still have a
nonzero overlap.

Let us put a thermometer in the projected disk and read off $Q$ as
the sphere heats up. Start at $Q=1/2$. What are the chances of a
reading outside $[1/3,2/3]$ a moment later? Set the clock so that the
mean of a coordinate decays as $e^{-s}$. The probability at time $s$
is then about $2.55s$ for small $s$. Even the thinnest strip of the
shaded region away from our starting point gets its share at first order.

The paper is organized as follows. In Sections~\ref{geometry} and
\ref{volume} we introduce the free ball and its 2 volumes. In
Sections~\ref{couplings} and \ref{fixed} we study invariant traces and
polynomials. In Sections~\ref{radiallaw} and \ref{corners} we compute
the laws of the squared radius and of rectangular sums. Sections~\ref{elsewhere}
and \ref{triples} deal with Grassmannians, complex balls and matrix
points. In Sections~\ref{markov} and \ref{bridge} we follow the radius
one coordinate at a time. We discuss heat and the Dirichlet problem
in Section~\ref{ballheat} and return to the boundary in Section~\ref{boundary}.

\medskip
\noindent\emph{Acknowledgments.} We thank Claude for a careful reading,
independent checks of the formulas and the numerical estimate for
the backwards step.

\section{The ball and the 2 hemispheres}\label{geometry}

Cut an orange in half and lay it on the table, with the cut face
down. Looking from above we see a disk. We can recover the height of
the peel above any point $(x,y)$ of the disk, in suitable units, by
taking the square root
\[
 t=\sqrt{1-x^2-y^2}.
\]
If we put back the other half of the orange, we have a choice of 2
heights, except along the equator. Let us do this with matrices. The
first operation works perfectly well. As for the second, how many
choices do we have?

We use the real free sphere of \cite{spheres} and the real free ball of
\cite{magic}. The word real means that each coordinate is self-adjoint.
We allow ourselves to multiply the coordinates in any order, keeping
track of the order in which we multiply them.

\begin{defn}
The free ball and the free sphere in $N\geq1$ coordinates are given by
the universal $C^*$-algebras
\[
 \begin{aligned}
 C(B^N_+)&=C^*\left(x_1,\ldots,x_N\,\middle|\,
              x_i=x_i^*,\quad \sum_i x_i^2\leq 1\right),\\
 C(S^{N-1}_+)&=C^*\left(u_1,\ldots,u_N\,\middle|\,
              u_i=u_i^*,\quad \sum_i u_i^2=1\right).
 \end{aligned}
\]
We call $Q=\sum_i x_i^2$ the squared radius of the ball and $1-Q$
its defect. Restriction to the sphere sends $x_i$ to $u_i$.
\end{defn}

To specify a point of the ball of size $n$ we give $N$ self-adjoint
complex $n\times n$ matrices $A_i$ satisfying the indicated inequality.
Thus for every vector $\xi$ we must have
\[
 \|A_1\xi\|^2+\ldots+\|A_N\xi\|^2\leq\|\xi\|^2.
\]
The same description applies on any Hilbert space. In particular
$\|A_i\|\leq1$, so for each polynomial the supremum of its norms over
all these points is finite. This gives the universal norm, after
identifying polynomials which agree at every point.

At size one we recognize the usual ball. More generally, commuting
matrices can be diagonalized together, giving us a list of ordinary
points. What else can happen? Consider 2 of the Pauli matrices, with
real coefficients $a,b$ in front of them,
\[
 A=a\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 B=b\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
We have $A^2+B^2=(a^2+b^2)I$, so once again our parameters run over
the ordinary disk. This time $AB=-BA$, and for $ab\ne0$ we can tell
$AB$ from $BA$ by applying them to the first basis vector.

There is a useful way of making small points out of large ones. Choose
a subspace $K$ with orthogonal projection $P$ and compress all the
coordinates to $K$. For $\xi\in K$ we have
\[
 \sum_i\|PA_i\xi\|^2\leq\sum_i\|A_i\xi\|^2\leq\|\xi\|^2,
\]
so the result is still in the ball. Even when we start on the sphere
we can land well inside it. In the example above take $a^2+b^2=1$
and compress to the first coordinate line. The result is $(0,b)$.

\begin{prop}\label{finitepoints}
Matrix points determine the norm of every element of $C(B^N_+)$.
In fact, for a polynomial $p$ of degree $d$ we have
\[
 \|p\|=\max_A\|p(A)\|
\]
with $A$ running over the points of size at most $1+N+\ldots+N^d$.
There are no polynomial relations among the $x_i$ in the algebra of
polynomials in $N$ self-adjoint letters.
\end{prop}
\begin{proof}
Take any operator point $A$ and any unit vector $\xi$. Form the space
$K$ spanned by $\xi$ and all the vectors
\[
 A_{i_1}\ldots A_{i_k}\xi,\qquad 1\leq k\leq d.
\]
With $B_i=PA_i|_K$ we have $p(B)\xi=p(A)\xi$. Indeed, reading each
word from right to left, every intermediate vector is already in $K$.
Thus the indicated matrix sizes suffice. At each size the ball is
compact, giving the maximum. Approximation by polynomials gives the
norm assertion for arbitrary elements.

To see that no words have been lost, take an orthonormal basis $e_w$
indexed by the words of length at most $d$, including the empty word.
Join each word $w$ to its children $iw$. Here is the picture for
$N=2$ and $d=3$.
\begin{center}
\begin{tikzpicture}[x=1.35cm,y=.78cm,thick,
  every node/.style={fill=white,inner sep=1.6pt,text=ink,font=\small}]
\node (r) at (0,0) {$\emptyset$};
\foreach \i/\x/\c in {1/-2/sea,2/2/wine}{
  \node (a\i) at (\x,-1) {$\i$};
  \draw[\c] (r)--(a\i);
  \foreach \j/\y/\b in {1/-1/sea,2/1/wine}{
    \node (b\j\i) at ({\x+\y},-2) {$\j\i$};
    \draw[\b] (a\i)--(b\j\i);
    \foreach \k/\z/\a in {1/-.5/sea,2/.5/wine}{
      \node (c\k\j\i) at ({\x+\y+\z},-3) {$\k\j\i$};
      \draw[\a] (b\j\i)--(c\k\j\i);
    }
  }
}
\end{tikzpicture}
\end{center}
Let $L_i e_w=e_{iw}$ up to the last level and let $L_i$ vanish
there. The matrix $L_i+L_i^*$ allows travel in both directions along
edges of color $i$. Since $\|L_i\|\leq1$, we obtain a ball point by
taking $A_i=(L_i+L_i^*)/(2\sqrt N)$. To reach level $d$ in $d$
steps from the root, we must go down at every step. Thus for $|w|=d$
the coefficient of $e_w$ in $p(A)e_{\emptyset}$ is the coefficient
of $w$ in $p$ divided by $(2\sqrt N)^d$. A nonzero leading term
therefore survives.
\end{proof}

Let us put back the missing coordinate. For a matrix point $A$ write
$D=I-\sum_i A_i^2$. A self-adjoint height $T$ must satisfy $T^2=D$,
so it commutes with $D$. On the kernel of $D$ it vanishes. On each
eigenspace $E_s$ with $s>0$ we can choose any orthogonal projection
$P_s$ on $E_s$ and put
\[
 T|_{E_s}=\sqrt s\,(2P_s-I_{E_s}).
\]
These are all the choices, by diagonalizing the restriction of $T$.
Thus $k$ simple positive eigenvalues give $2^k$ choices when the
remaining eigenvalues are zero. With a double positive eigenvalue we
can already vary a line continuously.

Take for instance the Pauli example with $a\ne0$ and $a^2+b^2<1$.
Writing $c=\sqrt{1-a^2-b^2}$, we can choose any of the heights
\[
 T=c\begin{pmatrix}\cos\theta&\sin\theta\\
                  \sin\theta&-\cos\theta\end{pmatrix}.
\]
All of them have eigenvalues $c,-c$. By the upper and lower hemispheres
we mean the parts of the sphere given respectively by $t\geq0$ and
$t\leq0$, where $t$ is the last coordinate. Thus all these points
escape both hemispheres.

We can even exhibit a continuous function on the free sphere which
vanishes on both hemispheres and which we can see at such a point.
Write $t_+=(|t|+t)/2$ and $t_-=(|t|-t)/2$. At $\theta=0$ we have
\[
 t_+ x_1 t_-\ \longrightarrow\
 \begin{pmatrix}c&0\\0&0\end{pmatrix}A
 \begin{pmatrix}0&0\\0&c\end{pmatrix}
 =\begin{pmatrix}0&ac^2\\0&0\end{pmatrix}.
\]
The coordinate in the middle makes all the difference, since
$t_+t_-=0$ everywhere. To describe the whole sphere we have to
allow all the choices of sign at once. There is a compact way
to say this, which we recall from \cite{magic}. We take the functions
on the ball and the functions of the height and identify the one
quantity on which they must agree, namely the square of the height.

\begin{prop}
Each closed hemisphere of $S^N_+$ projects isomorphically onto $B^N_+$.
For the whole sphere we have
\[
 C(S^N_+)\simeq C(B^N_+)*_{C([0,1])}C([-1,1]),
\]
where in this full amalgamated free product the coordinate on $[0,1]$
is identified with $1-Q$ on the ball and with $t^2$ on the interval.
\end{prop}
\begin{proof}
The substitutions $t=\sqrt{1-Q}$ and
$t=-\sqrt{1-Q}$ give the inverses for the 2 hemispheres. For the
full sphere we adjoin a self-adjoint contraction $t$ to the ball
coordinates, imposing just $t^2=1-Q$. Both copies of $C([0,1])$
are faithful since both functions take every value in $[0,1]$ already
at scalar points. The resulting universal relation is precisely that
of the sphere in $N+1$ coordinates.
\end{proof}

In particular forgetting a coordinate really gives the entire
universal ball. We now ask how the points of the ball are weighted
when we integrate.

\section{2 ways to fill a ball}\label{volume}

Let us take a walk from the center of the ordinary disk. How far
should we go? If we stop halfway, the smaller disk that we have
covered has area one quarter of the total area. Thus, for uniform
area, it is the square of the distance which we should choose
uniformly. In dimension $N$ we should give the distance $r$ the
density $Nr^{N-1}$, and choose the direction independently and
uniformly on the sphere.

Here is a second recipe. Fix $N,j\geq1$ and put $M=N+j$. We choose
a point uniformly on the sphere in $\mathbb R^M$ and keep its first
$N$ coordinates. How many coordinates should we throw away in order
to obtain volume on the ball?

To do the calculation we can
start with $M$ independent real standard Gaussians and divide the
vector by its length. Writing $U,V$ for the sums of squares in the
2 blocks before division, we obtain
\[
 Q=\frac{U}{U+V},\qquad Q\sim Beta(N/2,j/2).
\]
Indeed the change of variables $U=sv$, $V=(1-s)v$ has Jacobian $v$,
and the density separates into a function of $v$ and a multiple of
$s^{N/2-1}(1-s)^{j/2-1}$. For $j=2$ this gives
$P(\sqrt Q\leq r)=r^N$, just as for volume on the ball. Rotation
invariance takes care of the angles.

In the free case the last sentence deserves some attention. Recall
that the algebra of continuous functions on $O_M^+$ is generated
by the entries of a universal orthogonal matrix $u$ with self-adjoint
entries. Thus $u^tu=uu^t=1$. The multiplication of matrices gives
the comultiplication and the invariant integral is the Haar trace
$h$, characterized by
\[
 \Delta(u_{ai})=\sum_b u_{ab}\otimes u_{bi},\qquad
 (h\otimes id)\Delta(f)=(id\otimes h)\Delta(f)=h(f)1.
\]
We use the minimal tensor product. A tracial state is a positive
linear functional with $\tau(1)=1$ and $\tau(ab)=\tau(ba)$. We can
integrate polynomials with it, and each self-adjoint element $T$ has
an ordinary probability law, determined by
$\int f(s)\,d\mu_T(s)=\tau(f(T))$ for continuous $f$.

Write $v$ for the matrix of $O_N^+$. The rotations of the ball are given by
\[
 \alpha(x_i)=\sum_k v_{ik}\otimes x_k,\qquad
 \alpha(Q)=1\otimes Q .
\]
The second formula follows by summing first over $i$. A state $\tau$
is invariant when $(id\otimes\tau)\alpha(b)=\tau(b)1$ for every $b$.
On the free sphere the invariant state $h_N$ is unique \cite{spheres}.
Indeed averaging a word over the group contracts its indices in
noncrossing pairs. An innermost pair disappears by the sphere relation,
and continuing in this way leaves a scalar. On the ball even the first
pair can leave us with $Q$.

There is a handy way to obtain $h_M$. The first row of $u$ satisfies
the sphere relation. Its law is invariant under right translation,
by the Haar identity. Equivalently we can use the first column and
left translation, since transposing the generators preserves the
Haar trace. Thus integration on the sphere amounts to substituting
$x_i=u_{1i}$ and integrating on the group. In particular $h_M$ is
tracial. This gives us the following 2 choices of volume.

\begin{defn}
For a probability measure $\mu$ on $[0,1]$ the radial trace of squared
radius law $\mu$ is given by
\[
 \tau_\mu(p)=\int_0^1 h_N\big(p(\sqrt s\,u_1,\ldots,\sqrt s\,u_N)\big)\,d\mu(s),
\]
where the $u_i$ are the coordinates of $S^{N-1}_+$. The radial volume
$\tau_{rad}$ uses $d\mu(s)=(N/2)s^{N/2-1}\,ds$.
The projected trace is given by
\[
 \tau_{N,j}(p)=h\big(p(u_{11},\ldots,u_{1N})\big)
\]
with $u$ of size $M=N+j$. We call $\tau_{N,2}$ the projected volume.
\end{defn}
The radial trace is invariant by construction. The projected trace is also
invariant, by rotating the retained coordinates and leaving the others
alone. As computed in \cite{magic}, at $j=2$ we have
\[
 \tau_{rad}(x_1^2)=\tau_{N,2}(x_1^2)=\frac1{N+2},\qquad
 \tau_{rad}(x_1^4)=\frac2{(N+1)(N+4)},\quad
 \tau_{N,2}(x_1^4)=\frac2{(N+2)(N+3)} .
\]
Here is the arithmetic. In dimension $M$, symmetry gives
$h_M(x_i^2)=1/M$ and the single entry formula \cite{entry} gives
$h_M(x_i^4)=2/(M(M+1))$. For the radial volume we use these numbers
with $M$ replaced by $N$ and multiply by the moments $N/(N+2)$ and
$N/(N+4)$ of the independent radius. For the projected volume we
just put $M=N+2$.

Here is the fluctuation calculation of \cite{magic}.
For different $i,k$ we have $h_M(x_i^2x_k^2)=1/(M(M+1))$, by summing
over $k$ and removing the equal indices. Consequently
\[
 \tau_{N,j}(Q)=\frac NM,\qquad
 \tau_{N,j}(Q^2)=\frac{N(N+1)}{M(M+1)},\qquad
 \operatorname{Var}_{\tau_{N,j}}(Q)=\frac{Nj}{M^2(M+1)} .
\]
For the projected disk with $N=j=2$ the variance is $1/20$, as
compared with $1/12$ for ordinary area.

One could try to mend this disagreement by changing the distribution
of the independent radius. But the radius then commutes with the coordinates, whereas
$\tau_{2,2}([Q,x_1]^*[Q,x_1])=1/70$ by \cite{magic}.
This is a good place to distinguish 2 meanings of the word support.
Given a trace, we can divide out the ideal of elements $b$ with
$\tau(b^*b)=0$. We call the resulting algebra reduced, and the trace
on it is faithful. In this algebra the spectrum of a self-adjoint
element is precisely the support of its law. Indeed a continuous function $f\geq0$ nonzero somewhere on the spectrum has strictly positive integral. In the universal ball, on the other hand, $Q$ has
spectrum $[0,1]$, as we see simply by using scalar points. Thus even
a very small interval of spectral values in the reduced algebra
is quite compatible with the existence of all the points of
the ball.

In particular it makes sense to speak of 2 reduced balls, one for
each of our volumes. In the radial case the squared radius has the
entire interval as spectrum. For the projected volume the variance
alone gives us very little information about the spectrum. For
instance both the uniform law on an interval centered at $1/2$ of
half-length $\sqrt{3/20}$ and the law with density $6s(1-s)$ on
$[0,1]$ have variance $1/20$. One has a hole and the other does not.

\section{What the radius forgets}\label{couplings}

Suppose now that we agree on the law $\mu$ of the squared radius.
In fact let us agree on the integral of every continuous function of
$Q$. What could we measure next?

For a first experiment take $s,t\in[0,1]$, put $m=\min(s,t)$ and
form a point of the free disk by taking
\[
 A_1=\begin{pmatrix}0&\sqrt m\\ \sqrt m&0\end{pmatrix},
 \qquad A_2=\begin{pmatrix}\sqrt{s-m}&0\\0&\sqrt{t-m}\end{pmatrix},
 \qquad A_1^2+A_2^2=\begin{pmatrix}s&0\\0&t\end{pmatrix}.
\]
Suppose $0<s<t$. The first matrix takes us from the $s$-eigenspace
of the squared radius to its $t$-eigenspace. Applying the matrix again
brings us back to the original line. Thus we can look at the radius
before and after the application of a coordinate.

\begin{prop}\label{tworadii}
Let $\tau$ be a tracial state on $C(B^N_+)$ with squared radius law
$\mu$. There is a unique positive measure $\eta_\tau$ on the unit square
such that
\[
 \int f(s)g(t)\,d\eta_\tau(s,t)
 =\sum_i\tau\big(f(Q)x_i g(Q)x_i\big)
\]
for all continuous $f,g$. It is symmetric and both marginals are
$s\,d\mu(s)$. Moreover, averaging $\tau$ over $O_N^+$ leaves this
measure unchanged.
\end{prop}
\begin{proof}
For matrices with normalized trace, diagonalize $Q$ and denote its
diagonal entries by $s_1,\ldots,s_n$. We simply put the mass
\[
 \frac1n\sum_i |(x_i)_{ab}|^2
\]
at $(s_a,s_b)$, for every $a,b$. The row sum at $a$ is $s_a/n$.

In general let $L$ and $R$ be left and right multiplication by $Q$ on
$L^2(\tau)$. These are commuting self-adjoint contractions with spectra
in $[0,1]$. Take their joint spectral measures at the vectors $x_i$
and add them up. This gives the formula, which determines the measure
since sums of products $f(s)g(t)$ are dense in the continuous functions
on the square. Traciality gives symmetry, and setting $g=1$ gives the
first marginal. Finally $\alpha$ fixes $\sum_i f(Q)x_i g(Q)x_i$ by
orthogonality of the rotation matrix, proving the last assertion.
\end{proof}
The total mass is the mean squared radius. If we keep track only of
the mean squared change in $Q$, with these weights, we obtain
\[
 \mathcal E(\tau)=\int(s-t)^2\,d\eta_\tau(s,t)
   =\sum_i\tau\big([Q,x_i]^*[Q,x_i]\big).
\]
Indeed $(L-R)x_i=[Q,x_i]$. Thus $\mathcal E(\tau)=0$ exactly when the
measure is carried by the diagonal, or equivalently when $Q$ commutes
with all the coordinates in the tracial representation.

For an invariant trace this last condition already implies
$\tau=\tau_\mu$, the radial trace. To see this, average a word of
length $2k$ over the rotations. Each noncrossing pairing of the output
indices contributes the same $Q^k$, since we can remove one innermost
pair at a time and move its $Q$ out of the way. The sum of the scalar
coefficients is the spherical integral of the word, as we see by
putting $Q=1$. Odd words have integral zero. This proves the assertion.

For a numerical example, consider the projected disk with
$N=j=2$. We know the total mass of $\eta_\tau$ and both its first
moments. We can now compute the mixed moment as well. Indeed
\[
 \int s^2\,d\eta_\tau=\tau(Q^3)=\frac15,\qquad
 \int st\,d\eta_\tau=\frac15-\frac12\cdot\frac1{35}=\frac{13}{70}.
\]
The first equality of values uses symmetry under $Q\to1-Q$ together
with $\tau(Q^2)=3/10$. For the second we used the commutator calculation
of \cite{magic}. If we replace this trace by the radial trace with
exactly the same law of $Q$, the mixed moment increases to $1/5$.

How much freedom do we have away from the diagonal? Recall that a
coupling of $\nu$ with itself is a probability measure on the square
with both marginals equal to $\nu$. It is symmetric if it is unchanged
by the interchange of the 2 coordinates.

\begin{thm}\label{couple}
Let $N\geq2$ and let $\mu$ be a probability measure on $[0,1]$ with
$p=\mu((0,1])>0$. Write $\nu$ for its conditional law on $(0,1]$.
There is an affine injection from the symmetric couplings of $\nu$
with itself into the invariant traces having squared radius law $\mu$.
The latter set is a singleton exactly when $\nu$ is a point mass.
\end{thm}
\begin{proof}
With weight $p$ take the normalized matrix trace at
$(A_1,A_2,0,\ldots,0)$ from the beginning of the section and integrate
over the chosen symmetric coupling $\pi(ds\,dt)$. With weight $1-p$
take evaluation at zero. This gives a trace $\varphi$. Apply the Haar
trace $h$ of $O_N^+$ to obtain
\[
 \tau=(h\otimes\varphi)\alpha .
\]
Haar invariance makes $\tau$ invariant, and the tensor product of
the 2 traces is tracial. Since $\alpha$ fixes $Q$, its law is still $\mu$.

By Proposition~\ref{tworadii} we can compute $\eta_\tau$ before
averaging. Away from the diagonal we have
\[
 d\eta_\tau(s,t)=p\min(s,t)\,d\pi(s,t).
\]
Indeed $A_2$ contributes only on the diagonal, and the 2 entries of
$A_1$ give equal contributions after integration by symmetry. Thus
we recover $\pi$ off the diagonal by division, as $\pi$ gives no mass
to either axis. Its first marginal then determines the missing diagonal
part. This proves injectivity, and the construction is affine.

If $\nu$ is not a point mass, its diagonal and product couplings are
distinct, as are all their convex combinations. If $\nu=\delta_a$,
faithfulness in the tracial representation gives $Q=aP$ for a projection
$P$. Since $x_i^2\leq aP$, each $x_i$ vanishes on $1-P$ and commutes
with $P$. The preceding characterization of radial traces applies.
\end{proof}
When $\mu=\delta_0$ all coordinates vanish in the tracial representation.
Thus uniqueness holds precisely for laws supported on some $\{0,a\}$. For an illustration take $\mu$
uniform on $[0,1]$. We can arrange for $t$ to equal $s$, to be independent
of $s$, or to equal $1-s$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab/\val in {0/{Same}/{0},4.6/{Independent}/{1/30},9.2/{Opposite}/{1/24}}{
\begin{scope}[shift={(\x,0)}]
\fill[ink!4] (0,0) rectangle (2.1,2.1);
\ifdim\x pt=0pt \draw[sea,line width=2pt] (0,0)--(2.1,2.1);
\else\ifdim\x pt<5pt \fill[sea!33] (0,0) rectangle (2.1,2.1);
\else\draw[sea,line width=2pt] (0,2.1)--(2.1,0);\fi\fi
\draw[ink!65] (0,0) rectangle (2.1,2.1);
\node[below] at (1.05,0) {\small\lab};
\node[below,sea] at (1.05,-.45) {\small$\mathcal E=\val$};
\node[left] at (0,1.05) {$t$}; \node[right] at (2.1,0) {$s$};
\end{scope}}
\end{tikzpicture}
\end{center}
These are pictures of the couplings $\pi$. All 3 have identical
projections on both axes. The values underneath come from integrating
$\min(s,t)(s-t)^2$. For instance in the last picture we obtain
$2\int_0^{1/2}s(1-2s)^2\,ds=1/24$.

Let us now confine ourselves to 2 concentric spheres. How large
can the commutators be? There is a small table worth keeping in
mind. If $s<t$ are the 2 squared radii and $p$ is the probability
of the smaller one, the measure $\eta_\tau$ looks as follows, for
some number $a$.
\[
 \begin{array}{c|cc|c}
 &s&t&\\ \hline
 s&ps-a&a&ps\\
 t&a&(1-p)t-a&(1-p)t\\ \hline
 &ps&(1-p)t&
 \end{array}
\]
The number $a$ is the amount of mass which travels in each direction.
On paper we can increase it until one of the diagonal entries becomes
zero. Can we realize the resulting table by actual coordinates?
For $p=1/2$ the answer is already given by our first 2 matrices.

\begin{thm}\label{shells}
Let $N\geq2$, $0<s<t\leq1$ and $\mu=p\delta_s+(1-p)\delta_t$ with
$0<p<1$. Every tracial state with squared radius law $\mu$ satisfies
\[
 0\leq\mathcal E(\tau)\leq 2(t-s)^2\min\{ps,(1-p)t\}.
\]
Every value in this interval occurs for an invariant trace if
$p\leq1/2$, or if $t/s\leq N-1$, or if $t/s=N$.
\end{thm}
\begin{proof}
The mass of $\eta_\tau$ at $(s,t)$ cannot exceed either of the
corresponding marginal masses. Symmetry gives the upper bound. The
radial trace gives zero, so by convexity it suffices to attain the
upper bound. All examples can be averaged by Proposition~\ref{tworadii}.

For $p\leq1/2$ use our initial matrices with weight $2p$, and a scalar
point of squared radius $t$ with weight $1-2p$. The mass at $(s,t)$
is $ps$, as required. In particular for equal weights the exact range
of $\mathcal E$ is $[0,s(t-s)^2]$ in every dimension $N\geq2$.

For the other cases, start with the balanced choice $ps=(1-p)t$.
Suppose first $t/s=a/b$ is rational. Cut $[0,a]$ into $a$ intervals
of length one and, separately, into $b$ intervals of length $a/b$.
Here is the construction for $a=3,b=2,N=3$.
\begin{center}
\begin{tikzpicture}[x=1.6cm,y=1cm]
\foreach \x/\y/\c in {0/1/sea,1/1.5/wine,1.5/2/ochre,2/3/sea}{
 \fill[\c!30] (\x,0) rectangle (\y,.53);
 \node[\c] at ({(\x+\y)/2},.265) {\small$\pgfmathparse{\y-\x}\pgfmathprintnumber{\pgfmathresult}$};}
\draw[ink] (0,.53)--(3,.53) (0,0)--(3,0);
\foreach \x in {0,1,2,3}\draw[ink] (\x,.53)--(\x,.72);
\foreach \x in {0,1.5,3}\draw[ink] (\x,0)--(\x,-.19);
\begin{scope}[shift={(4.2,.26)}]
\draw[sea,very thick] (0,.61)--(.5,-.61) (2,.61)--(1.5,-.61);
\draw[wine,very thick] (1,.61)--(.5,-.61);
\draw[ochre,very thick] (1,.61)--(1.5,-.61);
\foreach \x in {0,1,2}\fill[ink] (\x,.61) circle (2pt);
\foreach \x in {.5,1.5}\fill[ink] (\x,-.61) circle (2pt);
\node[right] at (2.2,.61) {$s$};
\node[right] at (2.2,-.61) {$t$};
\end{scope}
\end{tikzpicture}
\end{center}
Take one vertex for each interval. For each overlap of positive length
$l$ draw an edge of weight $\sqrt{sl}$ between the 2 vertices. Color
the overlaps in order, cycling through $N$ colors. At any vertex the
overlaps are consecutive. A short interval meets at most 2 long ones
in positive length. A long one meets at most $N$ short ones if its
length is at most $N-1$, and exactly $N$ if its length equals $N$.
Thus edges of the same color have no common endpoint.

Use the weighted adjacency matrices of the colors as our coordinates.
Their squares are diagonal. The sum has value $s$ at each short vertex
and $t$ at each long one. The normalized trace gives $p=a/(a+b)$
and all of $\eta_\tau$ is off the diagonal, as desired. Irrational
ratios below $N-1$ follow by approximation from below with $s$ fixed,
taking a weak-$*$ limit point of the states. Finally mixing a balanced
example with evaluation on either sphere gives any desired $p$,
and still uses up the smaller of the 2 marginal masses.
\end{proof}

For example take $s=1/2,t=1$ and $p=2/3$. In the free disk the
maximum is $1/6$. We need only the $2$ edges of a star, with
\[
 A_1=\frac1{\sqrt2}\begin{pmatrix}0&1&0\\1&0&0\\0&0&0\end{pmatrix},
 \qquad
 A_2=\frac1{\sqrt2}\begin{pmatrix}0&0&1\\0&0&0\\1&0&0\end{pmatrix}.
\]
The center of the star has squared radius $1$, and both leaves have
squared radius $1/2$. The couplings of Theorem~\ref{couple}
can only give $\mathcal E\leq1/12$ here, since
$\pi(\{(s,t)\})\leq1/3$. So our first construction misses some volumes.

We can ask a more precise question. Suppose we have measured the
whole of $\eta_\tau$ as well as $\mu$. Do we know the trace now?

\begin{prop}
For $N\geq2$ and $\mu=(\delta_s+\delta_t)/2$ with $0<s<t\leq1$,
even after fixing $\eta_\tau$ the set of invariant traces can be
infinite dimensional.
\end{prop}
\begin{proof}
Go back to our first $2$ matrices, replacing $m$ everywhere by a
number $u\in[0,s]$. Average the normalized trace over rotations and
then integrate in $u$ against any probability law $\lambda$. The
mass of $\eta_\tau$ at $(s,t)$ is $\int u\,d\lambda(u)/2$. Since
the marginals are fixed, this mean determines the entire measure.

To recover $\lambda$ put $P=(t-Q)/(t-s)$ and consider
\[
 F=P\left(\sum_i x_i(1-P)x_i\right)P .
\]
This element is fixed by rotations. On our $2$ matrices $P$ is the
first diagonal matrix unit and $F=uP$. Thus
$2\tau(F^k)=\int u^k\,d\lambda(u)$ for $k\geq1$, recovering the law.
Already the uniform measures on the pairs $\{v,s-v\}$ with $0<v<s/2$
have the same mean and disjoint supports. They give an infinite
affinely independent family of traces.
\end{proof}

\section{What do rotations leave fixed?}\label{fixed}

Let us put a few more instruments on the ball. We already have $Q$,
and from any invariant polynomial $b$ we can make another one by putting
a pair of equal letters around it and summing. Write
\[
 \Phi(b)=\sum_{i=1}^N x_i b x_i .
\]
Indeed applying the rotation $\alpha$ to this expression gives
$\sum_{ijk}v_{ij}v_{ik}\otimes x_j b x_k=1\otimes\Phi(b)$.
We can also multiply any 2 of our invariants. Beginning with $1$ we
obtain $Q=\Phi(1)$ in degree $2$, then $Q^2$ and $\Phi(Q)$ in degree
$4$. The difference between the latter 2 can be quite substantial.

For instance, take $A_1,A_2$ as in Section~\ref{couplings} with
$0<s<t$. On the first basis vector $Q^2$ has value $s^2$, whereas
$\Phi(Q)$ has value $st$. The latter remembers that the first
coordinate took us to the other line and back.
In degree $6$ we can make the following $5$ polynomials.
\begin{center}
\begin{tikzpicture}[x=.395cm,y=.395cm]
\foreach \p/\lab in {0/{Q^3},7.3/{Q\Phi(Q)},14.6/{\Phi(Q)Q},21.9/{\Phi(Q^2)},29.2/{\Phi^2(Q)}}{
\begin{scope}[shift={(\p,0)}]
 \node[below] at (2.5,-.35) {$\lab$};
 \foreach \k in {0,...,5} \fill[ink] (\k,0) circle (.085);
\end{scope}}
\foreach \r/\s in {0/1,2/1,4/1,7.3/1,10.3/1,15.6/1,18.6/1,22.9/1,24.9/1,31.2/1}
 \draw[sea,thick] (\r,0) arc(180:0:\s/2);
\foreach \r in {9.3,14.6,30.2}
 \draw[ochre,thick] (\r,0) arc(180:0:1.5);
\foreach \r in {21.9,29.2}
 \draw[wine,thick] (\r,0) arc(180:0:2.5);
\end{tikzpicture}
\end{center}
To read a picture, put the same letter at the 2 ends of each string,
multiply from left to right and sum independently over the strings.
For example the fourth picture instructs us to take
\[
 \sum_{i,j,k}x_i x_j x_j x_k x_k x_i=\sum_i x_iQ^2x_i .
\]
On a sphere of squared radius $s$ all $5$ pictures give $s^3$.
For the projected disk even their integrals can differ. The first
picture integrates to $1/5$, while the second integrates to $13/70$,
by the mixed moment calculation of Section~\ref{couplings}. The
third has the same integral as the second, by traciality.

The pictures suggest 2 questions. Have we missed any invariants?
And have we perhaps counted some twice?

Recall the integration formula for $O_M^+$, with $M\geq2$, from
\cite{int}. Denote by $NC_2(n)$ the pairings of $n$ ordered points
which can be drawn above the line without crossings. Write
$\delta_\pi(I)=1$ when the indices of $I=(i_1,\ldots,i_n)$ agree along
each string of $\pi$, and $0$ otherwise. On this set of pairings put
\[
 G_M(\pi,\sigma)=M^{|\pi\vee\sigma|}.
\]
The exponent counts the connected components obtained by drawing
one pairing above the line and one below. In other words the join is
taken among all partitions. The rule is
\[
 h(u_{i_1j_1}\ldots u_{i_nj_n})=
 \sum_{\pi,\sigma\in NC_2(n)}
 \delta_\pi(I)G_M^{-1}(\pi,\sigma)\delta_\sigma(J).
\]
For odd $n$ the sum is empty. The reason for the inverse is that
averaging $u^{\otimes n}$ gives the orthogonal projection onto its
fixed vectors. The vectors with entries $\delta_\pi(I)$ form a basis
of this space and their Gram matrix is $G_M$.

As a check, in degree $4$ we have
\[
 G_M=\begin{pmatrix}M^2&M\\M&M^2\end{pmatrix},\qquad
 G_M^{-1}=\frac1{M^2-1}\begin{pmatrix}1&-1/M\\-1/M&1\end{pmatrix}.
\]
For a single row we add down the columns. Each sum gives
$1/(M(M+1))$, so the fourth moment of one coordinate is twice
this number. This also explains why the 2 ways of drawing a pair
of strings enter with equal weights.

On the universal ball we can read the answer to both questions
straight from the fixed vectors, since words are linearly independent.
A little care is necessary on the projected ball. In passing to the
reduced algebra we have divided out a whole ideal. What happened
to our polynomials?

\begin{prop}\label{algebraic}
For $1\leq N<M$ the first $N$ coordinates of the reduced free sphere
in $M$ coordinates satisfy no nonzero polynomial relation in
self-adjoint variables.
\end{prop}
\begin{proof}
First work on the universal sphere. If a polynomial $p$ satisfies
$h_M(p^*p)=0$, apply the rotation of the full sphere, denoted by $\beta$.
Averaging gives
\[
 (h\otimes id)\beta(p^*p)=h_M(p^*p)1=0
\]
by uniqueness of the invariant state, or by removing innermost
pairs. Write $\beta(p)=\sum_s a_s\otimes b_s$ with the $a_s$ orthonormal
for $h$. This is possible since the Haar inner product on the
polynomial Hopf algebra is nondegenerate \cite{wor}. Thus
$\sum_s b_s^*b_s=0$ in the universal sphere. All the $b_s$ vanish.
Evaluating the rotation at the identity gives $p=0$ there as well.

When $p$ uses only $N$ coordinates, every matrix point of the ball
can be inserted into this identity. Complete it by a positive square
root and as many zeros as necessary. Proposition~\ref{finitepoints}
now says that all coefficients of $p$ vanish.
\end{proof}
Thus a polynomial can detect the presence of a relation even after
the change of norm. Continuous functions have much more latitude.

\begin{thm}
For $N\geq2$, on either the universal ball or any projected ball,
the invariant polynomials have a basis indexed by noncrossing pairings.
As an algebra they are freely generated by the pictures in
which the first point is joined to the last.
\end{thm}
\begin{proof}
The homogeneous part of degree $n$ is identified with the tensor
power $(\mathbb C^N)^{\otimes n}$ by sending the elementary tensors to
words. This uses Propositions~\ref{finitepoints} and \ref{algebraic}.
The rotations preserve the degree and their fixed tensors give exactly
the asserted basis. Multiplication places pictures side by side.
Cutting after the partner of the first point, then repeating on what
remains, factors each picture uniquely into the stated generators.
\end{proof}
For instance $Q\Phi(Q)$ and $\Phi(Q)Q$ are distinct, even with just
$2$ coordinates and just one more coordinate hidden. Thus on every
one of these projected balls the algebra of invariants is already
noncommutative in a very concrete way. One can ask what happens on
taking the von Neumann algebra closure, a question studied in
\cite{aspects,zoo}.

We can read the same pictures in the opposite direction. On the
sphere an innermost pair is equal to one, so every picture evaluates
to one. Between the ball and the sphere lies the operation of summing
a pair over only some of the coordinates. This is what makes the
calculation of the radius interesting.

\section{Where is the volume?}\label{radiallaw}

We return to the projected ball. In order to find the law of $Q$ we
have to integrate words made up of adjacent pairs. We have
\[
 Q^m=\sum_{i_1,\ldots,i_m=1}^Nx_{i_1}x_{i_1}x_{i_2}x_{i_2}
                  \ldots x_{i_m}x_{i_m}.
\]
Suppose we contract 2 neighbors, that is, we set their indices equal
and erase the 2 letters. Contracting within a pair costs us a factor
$N$. Contracting across a gap between pairs fuses them into one pair,
with no factor. Here are the 2 operations on the word $iijj$.
\begin{center}
\begin{tikzpicture}
\foreach \x/\a/\lab in {0/0/{$N\sum_j x_j^2$},7/1/{$\sum_i x_i^2$}}{
\begin{scope}[shift={(\x,0)}]
\foreach \u/\v in {0/i,1/i,2/j,3/j}{
  \node at (\u*.65,0) {$x_{\v}$};}
\draw[sea,thick] (0,-.29) arc (180:360:.325) (1.3,-.29) arc (180:360:.325);
\draw[wine,thick] (\a*.65,.26) arc (180:0:.325);
\draw[->,ink] (2.43,0)--(3.12,0);
\node[right] at (3.3,0) {\lab};
\end{scope}}
\end{tikzpicture}
\end{center}
Stopping halfway through a pair will give us a recurrence with alternating coefficients.

Put $V=\mathbb C^M$ and $\eta=\sum_{a=1}^M e_a\otimes e_a$. Write
$H_n\subset V^{\otimes n}$ for the common kernel of the adjacent
contractions, and $f_n$ for its orthogonal projection. We use $H_0=\mathbb C$
and $H_1=V$. Denote by $C$ contraction on the first 2 legs, and by
$U$ insertion of $\eta$ on the left. Thus $CU=M$ and $U=C^*$ in
the appropriate degrees. Put
\[
 d_0=1,\quad d_1=M,\quad d_{n+1}=Md_n-d_{n-1},\qquad
 r_0=0,\quad r_n=d_{n-1}/d_n\quad(n\geq1).
\]
Here is the form of the Jones-Wenzl recursion \cite{magic} that we
need. It allows us to add one letter to the left of a tensor on which
all contractions vanish.

\begin{lem}\label{jw}
For $n\geq1$ let $T_n=(1\otimes f_n)U$ on $H_{n-1}$. Then
\[
 V\otimes H_n=H_{n+1}\oplus T_nH_{n-1},\qquad
 T_n^*T_n=r_n^{-1}1,\qquad f_{n+1}w=w-r_nT_nCw
\]
for $w\in V\otimes H_n$. The decomposition is orthogonal and both
summands are invariant under the tensor power of $u$.
\end{lem}
\begin{proof}
On $V\otimes H_n$ the contraction $C$ takes values in $H_{n-1}$.
Its kernel is $H_{n+1}$ and its adjoint is $T_n$. For $n=1$ the
formula is just subtraction of the component along $\eta$. At the
next steps write $y=\sum_a e_a\otimes y_a\in H_{n-1}$ and use the
preceding projection formula on the last $n$ legs. We get
\[
 T_n y=Uy-r_{n-1}\sum_a e_a\otimes T_{n-1}y_a .
\]
The first term contracts to $My$. In the second term contraction
selects $e_a$ from the cup, leaving $\sum_a f_{n-1}(e_a\otimes y_a)=y$.
Thus $CT_n=M-r_{n-1}=1/r_n$ as operators on $H_{n-1}$. This proves
all the projection formulas by induction. Finally cups and caps
intertwine the tensor powers by orthogonality of $u$, and so do the
projections built from them.
\end{proof}
In particular $\dim H_n=d_n$. Let $p_n$ send each basis string to
the corresponding word in the sphere coordinates, with $p_0(1)=1$.
For $z\in H_n$, $p_n(z)$ is a spherical harmonic of degree $n$,
meaning it is orthogonal to all shorter words. Indeed each noncrossing
pairing in the integration formula must pair 2 neighbors inside
the longer string, giving zero.

So much for the sphere in $M$ coordinates. We now come to the choice
of the $N$ letters which we are allowed to use on the ball.

Start with $z_0=1$. At an even stage we have a single tensor, and at
an odd stage a family of $N$ tensors. Define the operation $D$ by
\[
 (Dz_{2m})^i=e_i\otimes z_{2m},\qquad
 Dz_{2m+1}=\sum_{i=1}^N e_i\otimes z_{2m+1}^i.
\]
At each step put $w_{n+1}=Dz_n$ and $z_{n+1}=f_{n+1}w_{n+1}$, with
projections and contractions applied to each component when required.
Thus $z_1^i=e_i$ and $z_2=\sum_{i=1}^N e_i\otimes e_i-(N/M)\eta$.

\begin{lem}\label{cap}
Put $c_1=N$, $k_1=1$ and define
\[
 c_n=\begin{cases}N& n\text{ odd}\\1& n\text{ even}\end{cases}
           -r_{n-1}c_{n-1},\qquad k_n=1-r_{n-1}k_{n-1}
\]
for $n\geq2$. Then $Cw_{n+1}=c_n z_{n-1}$, and
$p_{n+1}(T_n y)=k_n p_{n-1}(y)$ for $y\in H_{n-1}$ and $n\geq1$.
\end{lem}
\begin{proof}
Both assertions at $n=1$ follow by summation, the second one using
$\sum_{a=1}^M x_a^2=1$. For the first induction write
\[
 Cw_{n+1}=CD^2 z_{n-1}-r_{n-1}c_{n-1}CDT_{n-1}z_{n-2}.
\]
For odd $n$ the first term contracts a whole pair, giving $Nz_{n-1}$.
For even $n$ its $i$-th component is $\sum_a\delta_{ia}z_{n-1}^a=z_{n-1}^i$.
In the second, contracting the new letter $e_i$ with the first leg of
the cup selects $e_i$ on its other leg. Thus
$CDT_{n-1}z_{n-2}=f_{n-1}Dz_{n-2}=z_{n-1}$.

For the other induction write $y=\sum_{a=1}^M e_a\otimes y_a$, with
$y_a\in H_{n-2}$. Expanding $f_n$ on $e_a\otimes y$ gives
\[
 T_n y=Uy-r_{n-1}\sum_{a=1}^M e_a\otimes T_{n-1}y_a .
\]
Under $p_{n+1}$ the cup disappears and the sum becomes
$k_{n-1}\sum_a x_a p_{n-2}(y_a)=k_{n-1}p_{n-1}(y)$, as desired.
\end{proof}
Let $P_m=p_{2m}(z_{2m})$ and $Y_m^i=p_{2m+1}(z_{2m+1}^i)$. In degree
zero and one these are $1$ and $x_i$. Putting $a_0=0$ and $a_n=r_n c_n k_n$
for $n\geq1$, the projection formula now reads
\[
 x_iP_m=Y_m^i+a_{2m}Y_{m-1}^i,\qquad
 \sum_{i=1}^N x_iY_m^i=P_{m+1}+a_{2m+1}P_m ,
\]
where $Y_{-1}^i=0$. Multiplying the first equation on the left by
$x_i$ and summing eliminates all the odd terms.

Here is the elimination in pictures. Start at level $2m$ and
multiply by a letter twice. At each step we can add a tensor leg,
with coefficient one, or contract a pair, with the coefficient
indicated by the subscript of the starting level.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.67cm]
\foreach \x/\a/\b/\lab in {0/1/2/{1},3.6/1/0/{a_{2m+1}},7.2/-1/0/{a_{2m}},10.8/-1/-2/{a_{2m}a_{2m-1}}}{
 \begin{scope}[shift={(\x,0)}]
 \draw[ink!27,dashed] (-.15,0)--(2.15,0);
 \draw[sea,very thick] (0,0)--(1,\a);
 \ifnum\a<0 \draw[wine,very thick] (0,0)--(1,\a);\fi
 \ifnum\b<\a \draw[wine,very thick] (1,\a)--(2,\b);
 \else\draw[sea,very thick] (1,\a)--(2,\b);\fi
 \fill[ink] (0,0) circle (1.7pt) (1,\a) circle (1.7pt) (2,\b) circle (1.7pt);
 \node[below] at (1,-2.14) {$\lab$};
 \end{scope}}
\end{tikzpicture}

{\small The 2 middle paths both bring us back to our starting level.}
\end{center}
Thus the coefficient of $P_m$ is a sum and that of $P_{m-1}$ a
product. For example $a_1=N/M$ and $a_2=(M-N)/(M(M+1))$.
The product $a_1a_2$ is the variance of $Q$. At the bottom level
we cannot step down, in agreement with the convention $a_0=0$.

To keep the expressions short we use the ratios $r_m$, which we
can compute by iterating the map $u\to1/(M-u)$ starting at zero.
The index in the final formulas counts pairs of letters.

\begin{prop}\label{jac}
Put $u_m=r_m$ and set
\[
 E_m=\frac{u_m(1-Nu_m)}{(1+u_m)(2-Mu_m)},\qquad
 F_m=\frac{N-u_m}{(1+u_m)(M-2u_m)} .
\]
The monic orthogonal polynomials for the law of $Q$ satisfy
\[
 QP_m=P_{m+1}+(E_m+F_m)P_m+E_m F_{m-1}P_{m-1},
\]
with $P_0=1$ and the last term omitted at $m=0$. Moreover $P_m(Q)$
belongs to the spherical harmonics of degree $2m$.
\end{prop}
\begin{proof}
Elimination gives the recurrence with $a_{2m},a_{2m+1}$ in place
of $E_m,F_m$. Hence $P_m$ is monic in $Q$ and the earlier pairing
argument gives orthogonality. To evaluate the coefficients set
$d_{-1}=0$. Multiplying the recursion for $c_n$ by $d_{n-1}$ gives
alternating sums. Using
\[
 \sum_{l=0}^{m-1}d_{2l}=d_{m-1}^2,\qquad
 \sum_{l=0}^{m-1}d_{2l+1}=d_{m-1}d_m
\]
we obtain
\[
 d_{2m-1}c_{2m}=d_{m-1}(d_m-Nd_{m-1}),\qquad
 d_{2m}c_{2m+1}=d_m(Nd_m-d_{m-1}).
\]
The formulas for $k_n$ use $1$ in place of $N$, with $M$ unchanged.
The sum identities telescope by $d_{2m}=d_m^2-d_{m-1}^2$ and
$d_{2m-1}=d_{m-1}(2d_m-Md_{m-1})$, both immediate from the
dimension recurrence. Substitution gives the stated fractions.
Since $r_{m+1}=1/(M-r_m)$, we have $0<r_m<1/(M-1)$ for $m\geq1$.
Taking inner products in degrees $m$ and $m-1$ gives
\[
 \|P_m\|_2^2=\langle P_m,QP_{m-1}\rangle
 =\langle QP_m,P_{m-1}\rangle=E_m F_{m-1}\|P_{m-1}\|_2^2 .
\]
The factors are positive by the bound on $r_m$, as required.
\end{proof}

\medskip
\noindent\textbf{The law of the squared radius.}
Take the disk obtained by keeping $N=2$ out of $M=4$ coordinates. The expressions
simplify to $E_m=u_m/(2+2u_m)$ and $F_m=1/(2+2u_m)$. In particular
the diagonal is constant, which reflects the symmetry $Q\to1-Q$.
Starting with $u_0=0,u_1=1/4,u_2=4/15$ we get
\[
 P_1=Q-\frac12,\qquad P_2=\left(Q-\frac12\right)^2-\frac1{20}.
\]
We can go on computing moments this way. In order to see the hole,
however, it is convenient to identify the polynomials.

For $M>2$ choose $0<t<1$ with $t+t^{-1}=M$ and set $q=t^2$. The
recurrence for $u_m$ gives $u_m=t(1-q^m)/(1-q^{m+1})$. Let
\[
 A=\lim_m F_m=\frac{N-t}{(1-t)(M+2)},\qquad
 B=\lim_m E_m=\frac{t(j-t)}{(1-t)(M+2)},\qquad \eta=\sqrt{B/A}.
\]
The limiting diagonal and off-diagonal are $A+B$ and $\sqrt{AB}$.
This suggests $Q=A+B+2\sqrt{AB}\,y$. We still have to rule out
isolated masses. Changing just the first entry can produce one.

For $N=1$ we square a coordinate with support
$[-2/\sqrt{M+2},2/\sqrt{M+2}]$ by \cite{entry}. Its orthogonal
polynomials are rescaled Rogers polynomials \cite{magic}. For $j=1$
we get $[(N-1)/(N+3),1]$ for $Q$ by complementation \cite{magic}.
For Askey-Wilson and easiness see \cite{easyaw}.

\begin{thm}\label{aw}
For $M=N+j>2$ the law of $(Q-A-B)/(2\sqrt{AB})$ is the normalized
Askey-Wilson measure with parameters
\[
 (a,b,c,d)=(-\eta,t\eta,t/\eta,-t^2/\eta)
\]
and base $q=t^2$. Its support is the whole interval $[-1,1]$.
\end{thm}
\begin{proof}
Use the normalization of Askey and Wilson \cite{aw} as given in
\cite{dlmf}. With $w=q^m$ their recurrence reads
\[
 2yR_m=\mathcal A_m(R_{m+1}-R_m)+\mathcal C_m(R_{m-1}-R_m)
                       +(a+a^{-1})R_m .
\]
Since $abcd=q^2$, its coefficients are
\[
 \begin{aligned}
 \mathcal A_m&=\frac{(1-abw)(1-acw)(1-adw)(1-qw)}
 {a(1-qw^2)(1-q^2w^2)},\\
 \mathcal C_m&=\frac{a(1-w)(1-bcw/q)(1-bdw/q)(1-cdw/q)}
 {(1-w^2)(1-qw^2)}
 \end{aligned}
\]
with $\mathcal C_0=0$. Substituting our parameters and cancelling gives
\[
 \begin{split}
 -\sqrt{AB}\,\mathcal A_m&=
 A\frac{(1+t\eta^2w)(1-qw)}{(1-tw)(1+qw)}=F_m,\\
 -\sqrt{AB}\,\mathcal C_m&=
 B\frac{(1-w)(1+tw/\eta^2)}{(1-tw)(1+w)}=E_m .
 \end{split}
\]
The last equalities use $u_m=t(1-w)/(1-qw)$. Also
$A+B+\sqrt{AB}(a+a^{-1})=0$. Thus in the $Q$ variable the diagonal
is $F_m+E_m$, and the product of the coefficients joining levels
$m-1,m$ is $F_{m-1}E_m$. Passing to monic polynomials gives exactly
Proposition~\ref{jac}.

Here $\eta^2=(1-Nt)/(N-t)\in[t^2,1]$. Thus the parameters have modulus
at most one and no pair product equals one. The orthogonality density
is positive on $(-1,1)$, with no atoms. This holds by continuity also
at $a=-1$ or $c=1$, since the numerator cancels the endpoint singularity.
Compact moments determine the measure.
\end{proof}
We can now answer the geometric question about the support.
\begin{thm}\label{support}
In the reduced projected ball with $N,j\geq1$ and $M=N+j>2$,
the spectrum of $Q$ is the interval
\[
 \left[\frac{N+1-2\sqrt{(Nj-1)/(M-2)}}{M+2},\
       \frac{N+1+2\sqrt{(Nj-1)/(M-2)}}{M+2}\right].
\]
It contains $0$ exactly when $N=1$ and $1$ exactly when $j=1$.
For $M=2$ the law of $Q$ is uniform on $[0,1]$.
\end{thm}
\begin{proof}
For $M>2$ we have
\[
 A+B=\frac{N+1}{M+2},\qquad AB=\frac{Nj-1}{(M-2)(M+2)^2}.
\]
The endpoints in Theorem~\ref{aw} become $(\sqrt A\pm\sqrt B)^2$.
The smaller one vanishes exactly when $\eta=1$, that is, $N=1$.
Interchanging the blocks replaces $Q$ by $1-Q$, settling the other
endpoint. At $M=2$ the formulas of Proposition~\ref{jac} with
$u_m=m/(m+1)$ give the shifted Legendre polynomials, as in the
free circle calculation of \cite{int,entry}.
\end{proof}
For $N=j=2$ the spectrum is $[1/2-1/\sqrt6,1/2+1/\sqrt6]$.
So the smallest distance from the origin is about $0.303$ and
the largest is about $0.953$. The radially filled disk has all
distances between $0$ and $1$.

Let us draw the densities. The classical and half-liberated laws
in \cite{magic} have densities $1$ and $6s(1-s)$, with variances
$1/12$ and $1/20$. Indeed the complex sphere model of \cite{spheres}
gives in the second case the sum of the first 2 squared moduli of a
uniform vector in $\mathbb C^4$, hence a $Beta(2,2)$ law.
For the free sphere we use Theorem~\ref{aw}. Explicitly, with
$z=e^{i\theta}$, the probability element at $s=1/2+\cos\theta/\sqrt6$
is proportional to
\[
 \left|\prod_{l=0}^\infty \frac{1-q^l z^2}
 {(1-aq^l z)(1-bq^l z)(1-cq^l z)(1-dq^l z)}\right|^2\,d\theta ,
 \qquad 0<\theta<\pi .
\]
Dividing by $|ds/d\theta|$ and normalizing gives the density in the
picture. The same product works for any $M>2$ and $N<M$, with
$s=A+B+2\sqrt{AB}\cos\theta$ and the appropriate parameters.
\begin{center}
\begin{tikzpicture}[x=10cm,y=2.05cm]
\fill[sea!5] (.091752,0) rectangle (.908248,1.76);
\foreach \x in {0,.25,.5,.75,1} {
 \draw[ink!20,very thin] (\x,0)--(\x,1.76);}
\foreach \y in {0.5,1,1.5} {
 \draw[ink!20,very thin] (0,\y)--(1,\y);
 \node[left,ink] at (0,\y) {\small $\y$};}
\draw[ink!75] (0,1.76)--(0,0)--(1,0);
\foreach \x/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}
 \node[below,ink] at (\x,0) {\small $\lab$};
\draw[ink,densely dashed,thick] (0,1)--(1,1);
\draw[ochre,line width=1.1pt] (0,0) parabola bend (.5,1.5) (1,0);
\draw[sea,line width=1.35pt] plot[smooth] coordinates {
(0.091752,0.000000) (0.091953,0.098379) (0.092557,0.195664) (0.093564,0.290807) (0.094971,0.382854)
(0.096778,0.470977) (0.098983,0.554503) (0.101584,0.632921) (0.104578,0.705889) (0.107962,0.773225)
(0.111733,0.834887) (0.115887,0.890958) (0.120420,0.941621) (0.125328,0.987133) (0.130606,1.027806)
(0.136248,1.063986) (0.142249,1.096036) (0.148604,1.124325) (0.155305,1.149213) (0.162346,1.171046)
(0.169720,1.190152) (0.177421,1.206835) (0.185439,1.221374) (0.193768,1.234023) (0.202400,1.245012)
(0.211325,1.254547) (0.220535,1.262810) (0.230021,1.269964) (0.239773,1.276152) (0.249782,1.281500)
(0.260038,1.286119) (0.270530,1.290105) (0.281250,1.293543) (0.292185,1.296505) (0.303325,1.299056)
(0.314659,1.301250) (0.326176,1.303135) (0.337865,1.304753) (0.349714,1.306138) (0.361711,1.307322)
(0.373844,1.308330) (0.386102,1.309185) (0.398473,1.309905) (0.410943,1.310507) (0.423502,1.311004)
(0.436136,1.311407) (0.448833,1.311725) (0.461580,1.311966) (0.474366,1.312134) (0.487177,1.312233)
(0.500000,1.312266) (0.512823,1.312233) (0.525634,1.312134) (0.538420,1.311966) (0.551167,1.311725)
(0.563864,1.311407) (0.576498,1.311004) (0.589057,1.310507) (0.601527,1.309905) (0.613898,1.309185)
(0.626156,1.308330) (0.638289,1.307322) (0.650286,1.306138) (0.662135,1.304753) (0.673824,1.303135)
(0.685341,1.301250) (0.696675,1.299056) (0.707815,1.296505) (0.718750,1.293543) (0.729470,1.290105)
(0.739962,1.286119) (0.750218,1.281500) (0.760227,1.276152) (0.769979,1.269964) (0.779465,1.262810)
(0.788675,1.254547) (0.797600,1.245012) (0.806232,1.234023) (0.814561,1.221374) (0.822579,1.206835)
(0.830280,1.190152) (0.837654,1.171046) (0.844695,1.149213) (0.851396,1.124325) (0.857751,1.096036)
(0.863752,1.063986) (0.869394,1.027806) (0.874672,0.987133) (0.879580,0.941621) (0.884113,0.890958)
(0.888267,0.834887) (0.892038,0.773225) (0.895422,0.705889) (0.898416,0.632921) (0.901017,0.554503)
(0.903222,0.470977) (0.905029,0.382854) (0.906436,0.290807) (0.907443,0.195664) (0.908047,0.098379)
(0.908248,0.000000)
};
\foreach \x in {.091752,.908248}{
 \draw[wine,densely dotted] (\x,0)--(\x,1.76);
 \fill[wine] (\x,0) circle (1.3pt);}
\draw[ink,densely dashed,thick] (1.035,1.26)--(1.104,1.26);
\node[right] at (1.11,1.26) {\small Classical};
\draw[ochre,line width=1.1pt] (1.035,.9)--(1.104,.9);
\node[right] at (1.11,.9) {\small Half-liberated};
\draw[sea,line width=1.35pt] (1.035,.54)--(1.104,.54);
\node[right] at (1.11,.54) {\small Free};
\end{tikzpicture}

{\small The density of $Q=x_1^2+x_2^2$ after keeping $2$ of $4$ coordinates.}
\end{center}
The last 2 curves have the same first 3 moments, namely $1/2,3/10,1/5$.
Their fourth moments, from the beta integral and Proposition~\ref{jac},
are $1/7$ and $27/190$. The difference is only $1/1330$, despite the
visible gaps at the ends.

The density at an edge can be read directly from the product.
If $N,j>1$, all parameters have modulus strictly less than one.
The numerator has a double zero in $\theta$ at each end and the
change of variables removes one power. Thus in the $Q$ variable
the density vanishes as the square root of the distance to the edge.
For $N=1$ we have $a=-1$, cancelling the double zero at $\theta=\pi$.
The density then grows like $1/\sqrt Q$ at zero. Similarly $j=1$
gives a density of order $1/\sqrt{1-Q}$ at one.

The division by the radius in \cite{magic} for $j=1$ now works for every $j$. For $N\geq2$ in the reduced projected ball, $y_i=x_iQ^{-1/2}$
satisfies $\sum_i y_i^*y_i=1$. The order matters here, since
$y_i\sqrt Q=\sqrt Q\,y_i^*$ and $y_i$ need not be self-adjoint.

\section{From a row to a rectangle}\label{corners}

Take a free orthogonal matrix of size $M$. With a pencil, mark off
a piece of its first row. Square the entries there and add them up.
This is the squared radius of a projected ball. Now move the pencil
down a few rows. What law do we get?
\begin{center}
\begin{tikzpicture}[x=.375cm,y=.375cm]
\foreach \x/\l/\p/\name in {0/1/5/{A radius},14/3/5/{A rectangle},28/5/3/{Its transpose}}{
 \begin{scope}[shift={(\x,0)}]
 \fill[sea!13] (0,0) rectangle (\p,-\l);
 \foreach \i in {0,...,7}{
  \foreach \j in {0,...,7}{
   \ifnum\i<\l
    \ifnum\j<\p \fill[sea] (\j+.5,-\i-.5) circle (.17);
    \else \fill[ink!34] (\j+.5,-\i-.5) circle (.10);\fi
   \else \fill[ink!34] (\j+.5,-\i-.5) circle (.10);\fi
  }}
 \draw[wine,thick] (0,0) rectangle (\p,-\l);
 \draw[ink] (.3,.2)--(-.2,.2)--(-.2,-8.2)--(.3,-8.2)
          (7.7,.2)--(8.2,.2)--(8.2,-8.2)--(7.7,-8.2);
 \node[below] at (4,-8.6) {\small\name};
 \end{scope}}
\end{tikzpicture}
\end{center}
For $1\leq L,N<M$ put
\[
 Z=\sum_{a=1}^L\sum_{i=1}^N u_{ai}^2 .
\]
By transposition the answer must be symmetric in $L,N$. The notation
$u_k=r_k$ for a number in the recurrence could cause some confusion
here, so we use $r_k$ throughout this calculation.

\begin{prop}\label{rect}
The monic orthogonal polynomials for $Z$ satisfy
\[
 ZP_k=P_{k+1}+(E_k+F_k)P_k+E_k F_{k-1}P_{k-1},
\]
where $P_{-1}=0$, $P_0=1$, the last term is absent at $k=0$ and,
with $v=r_k$, the coefficients are
\[
 E_k=\frac{v(1-Lv)(1-Nv)}{(1-v^2)(2-Mv)},\qquad
 F_k=\frac{(L-v)(N-v)}{(1-v^2)(M-2v)} .
\]
In particular the first row is recovered by cancellation at $L=1$.
\end{prop}
\begin{proof}
For tensors of length $n$ write the matrix coefficient
\[
 [w,z]_n=\sum_{I,J}\overline{w_I}\,u_{i_1j_1}\ldots u_{i_nj_n}z_J .
\]
We use the same tensors on both sides, with $L$ letters on the left
and $N$ letters on the right. With the notation of Lemma~\ref{cap} put
\[
 P_k=[z_{2k}(L),z_{2k}(N)]_{2k},\qquad
 Y_k^{ai}=[z_{2k+1}^a(L),z_{2k+1}^i(N)]_{2k+1}.
\]
Multiplication on the left by $u_{ai}$ prepends $e_a$ to the first
tensor and $e_i$ to the second. On returning from odd to even degree
we sum over both indices. In either case we have applied the operation
$D$ on each side.

To project the resulting coefficient, split both tensors by
Lemma~\ref{jw}. The mixed terms vanish since the 2 summands are
orthogonal and invariant. The term in which both degrees go down uses
\[
 [T_n w,T_n z]_{n+1}=r_n^{-1}[w,z]_{n-1},
\]
because $T_n$ intertwines the tensor powers and $T_n^*T_n=r_n^{-1}1$.
Hence the coefficient of this term is
$r_n^2 c_n(L)c_n(N)/r_n$. Put $a_n=r_n c_n(L)c_n(N)$ and $a_0=0$.
With negative subscripts interpreted as zero we obtain
\[
 u_{ai}P_k=Y_k^{ai}+a_{2k}Y_{k-1}^{ai},\qquad
 \sum_{a,i}u_{ai}Y_k^{ai}=P_{k+1}+a_{2k+1}P_k .
\]
Eliminating the odd terms gives the desired recurrence, since the
formulas in the proof of Proposition~\ref{jac} give $a_{2k}=E_k$ and
$a_{2k+1}=F_k$. Each $P_k$ is now monic in $Z$. In integrating against
a shorter word, an innermost pair on the longer tensor gives zero.
This proves orthogonality, and the factors in the norm recurrence
are again positive.
\end{proof}
Let us see what we have bought with the second tensor. Take $D$ cards
and shuffle them. We count the cards among the first $p$ which land
in the first $m$ positions. For a uniform permutation the probability
of getting $k$ is
\[
 \frac{\binom mk\binom{D-m}{p-k}}{\binom Dp}.
\]
Indeed we are choosing a set of $p$ places, $k$ of them in the marked
part. Equivalently we add the entries in a rectangle of the permutation
matrix. Squaring these entries would make no difference.

We now allow the entries to be projections. Let $v$ be the fundamental
matrix of $S_D^+$, the universal matrix of projections with each row
and column adding up to one. The law under Haar integration of
\[
 H=\sum_{a=1}^m\sum_{i=1}^p v_{ai}
\]
is the free hypergeometric law \cite{bbc}. Already the mean $mp/D$
suggests taking $D=M^2$, $m=ML$, $p=MN$ and comparing $H$ with
$MZ$. The factor $M$ occurs because each square has mean $1/M$.
The surprise is that this comparison works for all the moments, even
when $\sqrt D$ is irrational.

\begin{lem}\label{continuation}
For $D\geq4$ the moments of $H$ are obtained by computing the moments
of $MZ$ by Proposition~\ref{rect} and substituting
\[
 M=\sqrt D,\qquad L=m/M,\qquad N=p/M .
\]
This substitution concerns the numbers in the recurrence.
\end{lem}
\begin{proof}
For $D\geq4$ the integration formula for the magic unitary gives
\[
 h(H^k)=\sum_{\pi,\sigma\in NC(k)}
 m^{|\pi|}p^{|\sigma|}G_D^{-1}(\pi,\sigma),\qquad
 G_D(\pi,\sigma)=D^{|\pi\vee\sigma|},
\]
where $NC(k)$ denotes all noncrossing partitions. Each row block gives
$m$ choices and each column block gives $p$. For integer $M,L,N$ in
the range of Proposition~\ref{rect}, the rectangle identity of
\cite{bbc,lil} gives precisely $h(H^k)=M^kh(Z^k)$.

To see the factors, replace a partition $\pi$ by the pairing
$\widehat\pi$ on $2k$ points which runs around its blocks. Double
each point and join the right leg to the left leg of the next point
of its block in cyclic order. This bijection gives
\[
 |\widehat\pi\vee\widehat\sigma|=
 k+2|\pi\vee\sigma|-|\pi|-|\sigma|.
\]
Indeed draw the blocks above and below the line as vertices joined
by $k$ edges, one per point. The boundary curves of a thin neighborhood
give the left hand side. Euler's formula on each planar component gives
the right hand side. Thus the pairing Gram matrix is $M^k$ times
$G_{M^2}$ multiplied on both sides by the diagonal $M^{-|\pi|}$.
On inversion the diagonal factors become $M^{|\pi|}$. Summing the
doubled indices in the rectangle gives $L^{|\pi|}N^{|\sigma|}$,
as required.

For fixed $k$ both computations are rational in $M,L,N$. On the
orthogonal side we simply expand the $k$-th power in the monic basis
and read the coefficient of $P_0$. Clear denominators. For any fixed
positive integers $L,N$ the resulting polynomial in $M$ vanishes for
all integers $M>\max(L,N)$. Its coefficients then vanish for all
positive integers $L,N$, hence identically. The denominators in
Proposition~\ref{rect} stay nonzero for real $M\geq2$, since
$r_k<1$ and $Mr_k<2$ by the recursion. This proves the substitution.
\end{proof}
For instance the diagonal at level zero and the first product below
the diagonal give
\[
 h(H)=\frac{mp}{D},\qquad
 \operatorname{Var}(H)=\frac{mp(D-m)(D-p)}{D^2(D-1)} .
\]
In the variance the 2 factors $D-m,D-p$ reflect the fact that
all randomness disappears as soon as the rectangle touches the
opposite edge in either direction. These are exactly the classical answers. In fact the first $3$ moments
agree, since crossings require at least $4$ points.

Complementing the rows replaces $H$ by $p-H$ in law, and complementing
the columns replaces it by $m-H$. Thus we can suppose $m,p\leq D/2$.
Empty rectangles give zero and with just one row or column $H$ is a
projection of trace $mp/D$. At $D=4$ the remaining case $m=p=2$ gives
twice the uniform variable of Theorem~\ref{support}. For $D\leq3$ the
group is classical. We are left with the following result.

\begin{thm}\label{hypergeom}
Let $D>4$ and $2\leq m,p\leq D/2$. Use $M,L,N$ of
Lemma~\ref{continuation}, $t+t^{-1}=M$, $0<t<1$, $q=t^2$ and set
\[
 g=\sqrt{\frac{1-Lt}{L-t}},\quad \eta=\sqrt{\frac{1-Nt}{N-t}},
 \quad A=\frac{t(L-t)(N-t)}{(1-t^2)^2},\quad B=Ag^2\eta^2 .
\]
Then $H$ has the law of $M(A+B+2\sqrt{AB}\,y)$, where $y$ has the
Askey-Wilson law of base $q$ with parameters
\[
 (a,b,c,d)=(-g\eta,tg/\eta,t\eta/g,-q/(g\eta)).
\]
The continuous part has support $[c_0-r,c_0+r]$ with
\[
 c_0=1+\frac{(m-2)(p-2)}{D-4},\qquad
 r=\frac2{D-4}\sqrt{\frac{(m(D-m)-D)(p(D-p)-D)}D}.
\]
The only possible atom is at zero, with mass $\max(1-mp/D,0)$.
\end{thm}
\begin{proof}
With $w=q^k$ substitute $r_k=t(1-w)/(1-qw)$ in Proposition~\ref{rect}.
The factors become
\[
 \frac{F_k}A=\frac{(1+tg^2w)(1+t\eta^2w)(1-qw)^2}{(1-qw^2)(1-q^2w^2)},
 \qquad
 \frac{E_k}B=\frac{(1-w)^2(1+tw/g^2)(1+tw/\eta^2)}{(1-w^2)(1-qw^2)}
\]
with $E_0=0$. Since $abcd=q^2$ these are exactly the factors giving
$F_k=-\sqrt{AB}\,\mathcal A_k$ and $E_k=-\sqrt{AB}\,\mathcal C_k$
in the proof of Theorem~\ref{aw}. Again
$A+B+\sqrt{AB}(a+a^{-1})=0$. This identifies all the moments by
Lemma~\ref{continuation}.

There is a small difference this time. From $2/M\leq L,N\leq M/2$
we get $t\leq g^2,\eta^2\leq1/t$. Thus $b,c\leq1$, $|d|\leq t$ and
$|qa|\leq t$. The positive pair products $ad,bc$ are both $q$.
Only $a$ can have absolute value bigger than one. This happens
exactly when $LN<1$, by multiplying out the inequality $g^2\eta^2>1$.

The orthogonality measure \cite{bryc} has a positive
density on $(-1,1)$, with just one extra mass when $a<-1$.
Its location $(a+a^{-1})/2$ becomes zero in the $H$ variable.
Writing $(z_1,\ldots,z_l;q)_\infty=\prod_{i=1}^l\prod_{n\geq0}(1-z_iq^n)$,
the weight in that case is
\[
 \frac{(a^{-2},bc,bd,cd;q)_\infty}{(b/a,c/a,d/a,abcd;q)_\infty}
 =\frac{(g^2\eta^2-1)(1-q)}{(g^2+t)(\eta^2+t)}
 =1-LN .
\]
Indeed each product cancels against a product shifted by one step.
The last equality uses $L=(1+tg^2)/(g^2+t)$ and its analogue for $N$.

Finally put $\lambda=Mt$, $\mu=M/t$. Then $\lambda+\mu=\lambda\mu=D$
and
\[
 MA=\frac{(m-\lambda)(p-\lambda)}{\lambda(D-4)},\qquad
 MB=\frac{(m-\mu)(p-\mu)}{\mu(D-4)} .
\]
Taking the sum and twice the geometric mean gives the stated center
and half-length. Compact support gives uniqueness.
\end{proof}
At $D=n^2$, $m=p=n$ we recover $c=r=2n/(n+2)$ and no atom
\cite{lil}. Now fix $D=16$, $m=2$ and add columns. The segments
give the continuous supports. Each dot has area proportional to
the mass at zero.
\begin{center}
\begin{tikzpicture}[x=4.8cm,y=.82cm]
\foreach \x/\n in {0/0,.5/{1/2},1/1,1.5/{3/2},2/2}{
 \draw[ink!19] (\x,.5)--(\x,3.55);
 \node[below] at (\x,.48) {\small $\n$};}
\foreach \y/\p/\r/\w in {3/2/.5/{3/4},2/4/.81649658/{1/2},1/8/1/{0}}{
 \node[left,ink] at (-.14,\y) {$p=\p$};
 \draw[sea,line width=2.8pt] (1-\r,\y)--(1+\r,\y);
 \node[right,wine] at (2.1,\y) {\small $\w$};}
\fill[wine] (0,3) circle (4.899pt);
\fill[wine] (0,2) circle (4pt);
\end{tikzpicture}
\end{center}
In the last line the rectangle represents a sum of $16$ projections,
each of trace $1/16$. This is just when the atom disappears. The
continuous spectrum reaches the origin at precisely the same moment.

\section{The same radius elsewhere}\label{elsewhere}

Put a lamp above a plane and look at the shadow of a unit segment.
If the segment points along the plane we see its whole length, and if
it points along the normal we see just a point. More generally, for a
plane $E$ through the origin and a unit vector $\xi$ the squared length
of the orthogonal projection is
\[
 \|p\xi\|^2=\xi^*p\xi,\qquad p=\text{projection onto }E.
\]
We can fix $E$ and turn the segment, or fix the segment and turn $E$.
With the usual uniform rotations we obtain the same answer.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\ang/\s in {0/90/0,4.6/45/{1/2},9.2/0/1}{
  \begin{scope}[shift={(\x,0)}]
    \fill[sea!12] (-.45,-.22)--(2.12,-.22)--(2.62,.22)--(.05,.22)--cycle;
    \draw[ink!40] (0,0)--(2.5,0);
    \coordinate (u) at (\ang:1.9);
    \coordinate (v) at ({1.9*cos(\ang)},0);
    \draw[densely dashed,ink!65] (u)--(v);
    \draw[ink,->,thick] (0,0)--(u);
    \draw[sea,line width=2pt] (0,0)--(v);
    \fill[wine] (v) circle (.052);
    \fill[ink] (u) circle (.045);
    \node[below] at (1,-.38) {$Q=\s$};
  \end{scope}}
\end{tikzpicture}

{\small The shadow has length $\sqrt Q$. In the middle the segment makes an angle
of $45^\circ$ with the plane.}
\end{center}
What if the rotations are free? Write $M=N+j$ with $N,j\geq1$ and
take the fundamental matrix $u$ of $O_M^+$. Rotating the projection
onto the first $N$ axes gives
\[
 p=u^t\,diag(1_N,0_j)\,u,\qquad
 p_{ab}=\sum_{i=1}^N u_{ia}u_{ib}.
\]
We have $p=p^*=p^2$ and $\sum_a p_{aa}=N$. The entries generate the
free Grassmannian algebra in the orbit realization of \cite{italian}.
We have to say where we generate this algebra. Inside the universal
algebra of $O_M^+$ we can evaluate $u$ at any real orthogonal matrix.
In particular each of our 3 pictures occurs, and $p_{11}$ has spectrum
$[0,1]$. Inside the reduced algebra we use the norm coming from the
Haar trace. We will see that even the possibility of evaluating at a
single plane depends on this choice.

By \cite{italian} the law of $p_{11}$ is the law of $Q$.
Real orthogonal rotations
will move the first basis vector to any point of the real sphere.
But if we try to diagonalize a numerical Hermitian matrix, we must
allow complex vectors. Can we turn the segment in all these directions
too? As a test take $\xi=(e_1+i e_2)/\sqrt2$. Then
\[
 \xi^*p\xi=\frac{p_{11}+p_{22}}2+\frac i2(p_{12}-p_{21}).
\]
The last term is a sum of commutators, and there is no reason to
drop it. In fact it is just what we need to preserve the law.

\begin{prop}
In the reduced Grassmannian algebra, for every unit vector
$\xi\in\mathbb C^M$ the element
\[
 \xi^*p\xi=\sum_{a,b}\bar\xi_a p_{ab}\xi_b
\]
has the law of $Q$ under $\tau_{N,j}$. For $M>2$ its spectrum is
the interval of Theorem~\ref{support}.
\end{prop}
\begin{proof}
For $\xi=e_1$ we have $p_{11}=\sum_{i=1}^N u_{i1}^2$. The antipode
$u_{ia}\to u_{ai}$ preserves the Haar trace. It reverses products,
which does no harm when taking powers of a single element. Thus we
recover exactly the law of the first $N$ squares in a row, summed
together. Faithfulness of the reduced trace gives the spectral assertion.

Real rotations take care of all real unit vectors. For a complex
direction we take $V\in U_M$ and form the $2$ by $2$ matrices
\[
 v_{ab}=\begin{pmatrix}0&\bar V_{ab}\\ V_{ab}&0\end{pmatrix}.
\]
Each entry is self-adjoint, and the 2 unitarity equations for $V$
give $v^tv=vv^t=1$. Thus we have a representation $\rho$ of the
universal algebra of $O_M^+$ sending $u_{ab}$ to $v_{ab}$.

On polynomials consider right translation $\beta=(id\otimes\rho)\Delta$.
It sends $u$ to $uv$, the factors being in separate tensor legs.
Writing $h$ for the Haar trace and $tr$ for normalized matrix trace,
we have $(h\otimes tr)\beta=h$. In particular
\[
 \|\beta(b)\|=\lim_{k\to\infty}
 \big((h\otimes tr)\beta((b^*b)^k)\big)^{1/(2k)}
 =\|b\|
\]
with reduced norms on the group leg, by faithfulness. This is why
we can translate in the reduced algebra even though the matrices $v_{ab}$
were constructed using the universal one.

Now $p$ goes to $v^t p v$. Grouping the 2 matrix coordinates together
gives the particularly simple formula
\[
 \beta(p)=
 \begin{pmatrix}V^*pV&0\\0&V^t p\bar V\end{pmatrix}.
\]
Each diagonal block preserves the Haar trace by $(h\otimes id)\beta(b)=h(b)1$.
In particular $p\to V^*pV$ gives a trace-preserving endomorphism
of the reduced Grassmannian algebra, with inverse obtained from $V^*$.
Taking $\xi$ as the first column of $V$ proves the result.
\end{proof}
For rank or corank one, \cite{italian} already rules out the coordinate
characters. Now a character can send the entries of $p$ to complex
numbers. This is just where we need the complex directions.

\begin{cor}
For $1\leq N<M$ and $M\geq3$, the reduced free Grassmannian algebra
has no characters.
\end{cor}
\begin{proof}
A character would give a Hermitian projection $P$ of rank $N$ on
$\mathbb C^M$, since $\sum_a p_{aa}=N$. Taking $\xi$ successively
in its kernel and its range would put both $0$ and $1$ in the common
spectrum of the preceding proposition. Theorem~\ref{support} excludes this.
\end{proof}
In our example $N=j=2$ this says that every unit segment, in any
fixed complex direction, has a shadow with length between $0.303$
and $0.953$, up to rounding. These are precisely the 2 extreme radii
of the projected free disk.

\medskip
Let us now make the ball itself complex. In the definition of
\cite{zoo} we have $N$ generators $z_i$ subject to
\[
 Q_1=\sum_i z_i^*z_i\leq1,\qquad Q_2=\sum_i z_i z_i^*\leq1 .
\]
These are the squared lengths of a column and a row. Setting both
equal to one gives the complex free sphere. Can we complete a ball
point by adding a height? A single extra coordinate $w$ would have
to satisfy
\[
 w^*w=1-Q_1,\qquad ww^*=1-Q_2 .
\]
By singular value decomposition, for square matrices this is possible
exactly when the 2 defects have the same eigenvalues with multiplicities. For example, take $z_1=e_{11}/\sqrt2$ and
$z_2=e_{12}/\sqrt2$ in $M_2(\mathbb C)$ as in \cite{zoo}. The
defects are $1_2/2$ and $e_{22}$, so one height will not do.
How many can we need? In this example we can take
\[
 w_1=e_{21}/\sqrt2,\qquad w_2=e_{22}/\sqrt2 .
\]
Both new coordinates send their inputs into the same line. We have
split the first defect into 2 pieces of rank one in order to fit
them into the second. With larger matrices we can arrange the same
kind of splitting by reading the diagonals of a square array.

\begin{thm}
Every point of the complex free ball in matrices of size $n$ can be
completed to a complex free sphere by adjoining $n$ coordinates of
the same size. This bound is sharp already for $N=2$.
\end{thm}
\begin{proof}
The defects $D_1=1-Q_1,D_2=1-Q_2$ have equal trace. Diagonalize
them in bases $(f_a)$ and $(g_b)$ with eigenvalues $s_a$ and $t_b$.
Write $T=\sum_a s_a=\sum_b t_b$. If $T=0$ we are done. Otherwise
consider the rectangular array of numbers $m_{ba}=t_b s_a/T$.
The column sums are $s_a$, and the row sums are $t_b$. Read off one
cyclic diagonal at a time, putting
\[
 w_k f_a=\sqrt{m_{a+k,a}}\,g_{a+k},\qquad 0\leq k<n ,
\]
where indices are taken modulo $n$. Each $w_k$ has orthogonal
columns and orthogonal rows in the chosen bases. Hence
$\sum_k w_k^*w_k=D_1$ and $\sum_k w_kw_k^*=D_2$.

For sharpness take a diagonal matrix and a weighted shift, given by
\[
 z_1 e_a=\sqrt{\frac{a-1}{n}}\,e_a,\qquad
 z_2 e_a=\sqrt{\frac{n-a}{n}}\,e_{a+1}\qquad(1\leq a\leq n),
\]
with $z_2e_n=0$. Each column receives total squared weight $(n-1)/n$.
The first row receives zero and every other row receives one.
Thus $D_1=1_n/n$ and $D_2=e_{11}$. Each added matrix must have
range in $\mathbb C e_1$, so at least $n$ are needed to supply
the rank of $D_1$.
\end{proof}
For the projected volume we keep the first $N$ coordinates of a
row of $U_M^+$ in its Haar representation. How are the 2 squared radii related?

\begin{prop}
For $N,j\geq1$ under the projected complex trace, $Q_1$ and $Q_2$
are freely independent and both have the law of the real $Q$.
\end{prop}
\begin{proof}
By free complexification \cite{unitary,zoo} we can take $z_i=w x_i$,
where $w$ is a Haar unitary free from the real row. Thus $Q_1=Q$
and $Q_2=wQw^*$. A centered polynomial in the latter has the form
$wf(Q)w^*$ with $f(Q)$ centered. Alternating these with centered
polynomials in $Q$ gives words of trace zero by freeness.
\end{proof}
This already has a consequence in the smallest case. Keep just one
entry $z$ of $U_2^+$. Both $z^*z$ and $zz^*$ are uniform on $[0,1]$.
With ordinary area on the disk we would get the very same 2 laws,
but the 2 variables would coincide. Here they generate an algebra
with no matrix points at all.

In general the common distribution function $F$ of $Q_1,Q_2$ is continuous,
by Theorem~\ref{aw} for $M>2$ and the uniform law for $M=2$.
Thus $F(Q_i)$ is uniform on $[0,1]$. It follows that
\[
 U=\exp(2\pi i F(Q_1)),\qquad V=\exp(2\pi i F(Q_2))
\]
are free Haar unitaries. This gives a convenient way to test
whether a representation by matrices is possible.

\begin{thm}
For $N,j\geq1$ the reduced projected complex ball algebra admits no
unital finite-dimensional representation.
\end{thm}
\begin{proof}
The reduced words in $U,V$ form an orthonormal
basis in the trace representation of the algebra they generate.
Since the trace is faithful, we can compute norms there. Left
multiplication by $U,V$ acts on the words by the 2 generators of
the free group.

For any 2 unitary matrices $A,B$ of the same size put
$T=U\otimes A+V\otimes B$. We claim that $\|T+T^*\|\leq2\sqrt3$.
Indeed the graph of reduced words is a tree with $4$ neighbors at
each vertex. Orient each edge away from the empty word. For a
finitely supported family of vectors $\xi$, the contribution from
an edge with parent $p$ and child $c$ to the quadratic form has
absolute value at most
\[
 2\|\xi_p\|\,\|\xi_c\|\leq
 \frac1{\sqrt3}\|\xi_p\|^2+\sqrt3\|\xi_c\|^2 .
\]
Each vertex has $3$ children and one parent, except the root which
has $4$ children. Summation gives the claim.

If $\rho$ were a unital representation into matrices, take
$A=\overline{\rho(U)}$ and $B=\overline{\rho(V)}$. In the image
under $\rho\otimes id$, both terms of $T$ fix $\sum_a e_a\otimes e_a$
by unitarity. Hence the image of $T+T^*$ has eigenvalue $4$,
a contradiction.
\end{proof}

\section{Where did the matrix points go?}\label{triples}

The complex ball had 2 radii to play with. What can we do with
a single one? In the real case the universal ball has matrix points
of every size, and these suffice to calculate every norm. We now
try to find just one matrix point of the reduced projected ball.

Let us keep $3$ coordinates of a free sphere in $M\geq4$ coordinates.
Write $A$ for the reduced algebra they generate. There are 2 things
we can do with these coordinates. We can rotate them, and we can
change their signs. In the latter operation, the signs themselves
can be matrices, or even operators on an infinite dimensional space.

More precisely, let $s_1,s_2,s_3$ be arbitrary self-adjoint unitaries
in a $C^*$-algebra with a faithful tracial state. We can make
the substitution
\[
 x_i\longrightarrow x_i\otimes s_i,\qquad i=1,2,3 .
\]
This is an isometric homomorphism on $A$. Indeed we can use the
diagonal orthogonal matrix with these $3$ signs followed by ones,
and apply the right translation argument of Section~\ref{elsewhere}.
The product trace is faithful on the minimal tensor product and
the moments are unchanged. The same argument applies to ordinary
orthogonal changes of the $3$ coordinates.

Let us try to realize $x_i$ by matrices $A_i$ of size $d$. For
ordinary signs our choice of matrices just has to work with any
of the $8$ sign patterns. Free signs impose a curious restriction
on their ranks.

To see where the restriction comes from, take the free product
$\Gamma=\mathbb Z_2*\mathbb Z_2*\mathbb Z_2$, with generators $g_i$.
A reduced word is a string in the $3$ letters with no immediate
repetitions. Put the empty word in the middle and arrange the others
according to their first letters. The drawing shows the first $2$ levels,
with $ij$ standing for $g_i g_j$.
\begin{center}
\begin{tikzpicture}[x=1.35cm,y=1cm]
\node[ink] (o) at (0,0) {$\emptyset$};
\foreach \x/\i/\j/\k/\c in {-3/1/2/3/sea,0/2/1/3/wine,3/3/1/2/ochre}{
 \node[\c] (a\i) at (\x,-.85) {$\i$};
 \node[\c] (b\i) at (\x-.65,-1.7) {$\i\j$};
 \node[\c] (c\i) at (\x+.65,-1.7) {$\i\k$};
 \draw[\c,thick] (o)--(a\i) (b\i)--(a\i)--(c\i);
}
\end{tikzpicture}
\end{center}
Multiplication on the left by $g_1$ takes everything outside the
first branch onto that branch, by adding an initial $1$. On the branch
itself the same operation erases the initial $1$. Each of our $3$
signs will therefore exchange one part of a partition with the whole
of its complement.

Suppose for a moment that we have an irreducible representation
on $\mathbb C^d$, sending $x_i$ to $A_i$. We are going to put a
positive matrix $R_i$ on each of the $3$ branches. Their sum will
be at most $R=1_d/d$. The important point is that we can arrange
\[
 (R-R_i)A_i=A_i R_i .
\]
This is the matrix analogue of exchanging the branch with its
complement. Let us do the construction.

The positive element
\[
 \sum_i(x_i\otimes1-1\otimes\bar A_i)^2\in A\otimes M_d(\mathbb C)
\]
cannot be invertible. In the given representation each difference
annihilates $\sum_a e_a\otimes e_a$. Now take the free signs, acting
by left multiplication by the generators $g_i$ on $l^2(\Gamma)$. The group trace on
the reduced group algebra is faithful. Thus the same sum is still
noninvertible after our isometric substitution.

Represent $A$ faithfully on $H$. A unit vector in
$H\otimes l^2(\Gamma)\otimes\mathbb C^d$ is a family of matrices
$\xi_g:\mathbb C^d\to H$ with $\sum_g\|\xi_g\|_{HS}^2=1$.
Taking approximate null vectors for the sum gives a sequence with
\[
 \sum_g\|x_i\xi_g-\xi_{g_i g}A_i\|_{HS}^2\longrightarrow0
 \qquad(i=1,2,3).
\]
Here the conjugate matrix acts on the right as $A_i$ by self-adjointness.
Let $C_i$ consist of words starting with $g_i$. Passing to a subsequence
we can form the limits
\[
 R=\lim\sum_g\xi_g^*\xi_g,\qquad R_i=\lim\sum_{g\in C_i}\xi_g^*\xi_g .
\]
Multiplication by $g_i$ interchanges $C_i$ and its complement. In
$\sum_{g\in C_i}\xi_{g_i g}^*x_i\xi_g$ we can move $x_i$ to either
side, with errors tending to zero by Cauchy-Schwarz. This gives
\[
 (R-R_i)A_i=A_i R_i .
\]
Summing instead over all words gives $RA_i=A_iR$. By irreducibility
and $\operatorname{Tr} R=1$ we get the promised $R=1_d/d$.
Here is the restriction on ranks.

\begin{lem}\label{ranks}
If $A_1,A_2,A_3$ are the images of $x_1,x_2,x_3$ under a unital
representation of $A$ on $\mathbb C^d$, then
\[
 \operatorname{rank} A_1+\operatorname{rank} A_2+
 \operatorname{rank} A_3\leq 2d .
\]
In fact each real linear combination of the $A_i$ has rank at most
$2d/3$.
\end{lem}
\begin{proof}
For the sum bound we can add over the irreducible parts.
In the irreducible case use the construction above.
Multiply $(R-R_i)A_i=A_i R_i$ by the inverse of $A_i$ on its range,
extended by zero on the kernel, and take traces. With $P_i$ the
range projection this gives
\[
 \frac{\operatorname{rank}A_i}{d}=2\operatorname{Tr}(P_iR_i)
 \leq2\operatorname{Tr} R_i .
\]
The 3 sets $C_i$ are disjoint, proving the sum bound.

Finally let $r$ be the largest rank in the real linear span. Almost
every direction has rank $r$, since a nonzero minor of order $r$
vanishes only on a set of measure zero on the sphere. A generic
orthogonal change of coordinates gives this rank to all $3$ matrices
at once. Hence $3r\leq2d$.
\end{proof}
The rank estimate says that every coordinate must have a large kernel.
The hole in the projected disk says that no 2 of these kernels can
meet in a nonzero vector. In fact we can use complex directions too.

\begin{lem}\label{directions}
There is a $\delta>0$ such that in every such representation, writing
$B,C,D$ for the images of the coordinates, we have
\[
 B^2+(\alpha C+\beta D)^*(\alpha C+\beta D)\geq\delta\,1
\]
whenever $\alpha,\beta\in\mathbb C$ and $|\alpha|^2+|\beta|^2=1$.
\end{lem}
\begin{proof}
Take the lower endpoint in Theorem~\ref{support} for $N=2$, so
$x_1^2+x_2^2\geq\delta\,1$. Complete $e_1$ and
$\alpha e_2+\beta e_3$ to a unitary basis of $\mathbb C^3$. Use the
$2$ by $2$ matrix model of Section~\ref{elsewhere} for this unitary,
leaving the remaining $M-3$ coordinates alone. Right translation
preserves the inequality. Its upper left corner gives the assertion
on applying the representation.
\end{proof}
It remains to see what the $3$ kernels can look like. This last
part of the argument takes place entirely in finite dimensions.

\begin{thm}
For $3\leq N<M$ the reduced real projected ball algebra has no
unital finite-dimensional representation.
\end{thm}
\begin{proof}
Restrict to the first $3$ coordinates. Rotate so that the first
matrix $B$ has maximal rank $r$ in the real span of $B,C,D$. Put
$K=\ker B$, $s=d-r$, $W=K^\perp$ and $J=(B|_W)^{-1}$. In the
decomposition $W\oplus K$ we have
\[
 B+zC=\begin{pmatrix}J^{-1}+zC_{11}&zT\\zT^*&zC_{22}\end{pmatrix}.
\]
For small real $z$ the upper left block is invertible and already
has rank $r$. The Schur complement must vanish. Its first 2
coefficients give $C_{22}=0$ and $T^*JT=0$. Thus $T=C|_K$ maps
$K$ to $W$, injectively by Lemma~\ref{directions}. The same holds
for $L=D|_K$, and applying the calculation to $C+D$ gives
\[
 T^*JT=L^*JL=0,\qquad T^*JL+L^*JT=0 .
\]
In the nondegenerate Hermitian form given by $J$, the space $TK$
is orthogonal to itself. Hence $s\leq r/2$. Lemma~\ref{ranks} gives
the reverse inequality, so $r=2s$.

Now use $2$ anticommuting signs $U,V$, for instance the Pauli
matrices. The triple $B\otimes1,C\otimes U,D\otimes V$ is another
representation. The first matrix still has maximal rank, since
its rank is $2r=4d/3$ and Lemma~\ref{ranks} applies in size $2d$.
Repeating the mixed identity gives
\[
 T^*JL\otimes UV+L^*JT\otimes VU=0 .
\]
Thus $T^*JL-L^*JT=0$ as well, and $T^*JL=0$. The orthogonal
complement of $TK$ for the form $J$ is $TK$ itself by dimension.
Hence $LK=TK$. The endomorphism $T^{-1}L$ of $K$ has a complex
eigenvalue, so some normalized complex combination of $T,L$
kills a nonzero vector of $K$. This contradicts Lemma~\ref{directions}.
\end{proof}
For $N\geq3$ the von Neumann algebras generated by the projected
coordinates are strongly solid $II_1$ factors \cite{zoo}. Here we have
excluded finite dimensional representations already on the reduced
$C^*$-algebras.

In dimension one the projected algebra is commutative. In dimension
$2$ the rank argument with $2$ signs gives no restriction at all.
So the disk once again has a question of its own.

\begin{question}
Does the reduced real ball obtained by keeping $2$ of $4$ coordinates
admit a unital representation by matrices of any finite size?
\end{question}

\section{Can the radius go backwards?}\label{markov}

Suppose we know the first $k$ coordinates of a free sphere in $M$ coordinates.
How much will the next square add? Put
\[
 Q_k=x_1^2+\ldots+x_k^2,\qquad
 \mathcal B_k=W^*(x_1,\ldots,x_k)
\]
in the tracial representation. Write $\mathbb E_k$ for conditional
expectation onto $\mathcal B_k$, that is, orthogonal projection in
$L^2$ onto the closed span of words in these $k$ letters.

The unseen squares add up to $1-Q_k$. Permuting them leaves our
information unchanged, so they all have the same conditional mean.
Thus, for $k<l<M$,
\[
 \mathbb E_k(Q_l)=Q_k+\frac{l-k}{M-k}(1-Q_k).
\]
Does $Q_k$ still suffice if we want the entire conditional law?

\begin{thm}\label{past}
For $1\leq k<l<M$ and any bounded Borel function $f$ we have
$\mathbb E_k(f(Q_l))\in W^*(Q_k)$. More precisely, writing
$P_m^{(k)}$ for the monic polynomial of Proposition~\ref{jac} at
$N=k$, we have
\[
 \mathbb E_k\big(P_m^{(l)}(Q_l)\big)
 =\prod_{a=1}^m\frac{1-lu_a}{1-ku_a}\ P_m^{(k)}(Q_k)
\]
for all $m\geq0$, with the empty product equal to one.
\end{thm}
\begin{proof}
Call an index visible if it is at most $k$. Let $R$ keep just the
coefficients with all indices visible. We have
\[
 z\in H_n,\quad Rz=0\quad\Longrightarrow\quad
 \mathbb E_k(p_n(z))=0 .
\]
Indeed, pair $p_n(z)$ against any word in the visible letters using
\cite{int}. A string joining 2 legs of $z$ forces an innermost
string joining neighbors there, giving zero by harmonicity. Otherwise
every leg of $z$ is matched to a visible letter, giving zero by $Rz=0$.

Write $z_n(l),w_n(l),c_n(l)$ for the quantities of Lemma~\ref{cap}
with $N=l$. The trick is to look at the first leg of a cup. We have
\[
 \begin{aligned}
 w_{2m}(l)&=\sum_{i=1}^l e_i\otimes f_{2m-1}
                       (e_i\otimes z_{2m-2}(l)),\\
 T_{2m-1}z_{2m-2}(l)&=\sum_{i=1}^M e_i\otimes f_{2m-1}
                       (e_i\otimes z_{2m-2}(l)).
 \end{aligned}
\]
After applying $R$ the 2 sums agree. Thus the projection formula gives
\[
 Rz_{2m}(l)=c_{2m}(l)\,R T_{2m-1}z_{2m-2}(l)
\]
since $1-r_{2m-1}c_{2m-1}(l)=c_{2m}(l)$. The same holds with $k$
in place of $l$.

Now $R T_n y$ depends only on $Ry$. Indeed in the expansion
$T_n y=Uy-r_{n-1}\sum_i e_i\otimes T_{n-1}y_i$ of
Lemma~\ref{cap} we need only the visible $i$, and then by induction
only $Ry_i$. Starting with $T_1=U$ and $z_0=1$ we get
\[
 Rz_{2m}(l)=\prod_{a=1}^m\frac{c_{2a}(l)}{c_{2a}(k)}\ Rz_{2m}(k).
\]
By the proof of Proposition~\ref{jac} these are exactly the ratios
in the statement. Apply our first observation to the difference
of the 2 harmonic tensors with this multiplier. Since
$P_m^{(k)}(Q_k)$ is already in $\mathcal B_k$, this proves the formula.
Polynomial approximation in $L^2$ of the law of $Q_l$ finishes the proof.
\end{proof}

This is the Markov property with all the earlier coordinates available.
Here is how much uncertainty remains after making our prediction.

\begin{cor}
Writing $d=M-k$ for the number of unseen coordinates and $b=l-k$
for the number we are about to uncover, we have
\[
 \mathbb E_k\big((Q_l-\mathbb E_k(Q_l))^2\big)
 =\frac{b(d-b)}{d^2}\,\frac{(1-Q_k)(d-1+Q_k)}{Md-1}
\]
for the conditional variance of $Q_l$.
\end{cor}
\begin{proof}
By Proposition~\ref{jac} we have $P_1^{(k)}(Q_k)=Z_k=Q_k-k/M$
and $P_2^{(k)}(Q_k)=Z_k^2-D_k Z_k-V_k$, where
\[
 D_k=\frac{(M-2k)(M-2)}{M(M^2-2)},\qquad
 V_k=\frac{k(M-k)}{M^2(M+1)} .
\]
The first 2 multipliers are $a=(d-b)/d$ and
$c=a(M(d-b)-1)/(Md-1)$. Thus the conditional variance is
\[
 (c-a^2)Z_k^2+(aD_l-cD_k)Z_k+V_l-cV_k .
\]
Replacing $Z_k$ by $Q_k-k/M$ and factoring gives the result.
\end{proof}
So the uncertainty is greatest halfway through the remaining
coordinates. The second factor depends only on where we start.

We can even describe the transition probabilities. Write $A_k,B_k$
for the constants in Theorem~\ref{aw} at $N=k$ and put
\[
 Y_k=\frac{Q_k-A_k-B_k}{2\sqrt{A_k B_k}},\qquad
 s_k=\frac{k-t}{1-kt},\qquad t+t^{-1}=M,\quad 0<t<1 .
\]
The times $s_k$ increase from $1$ to $1/q$, with $q=t^2$.

\begin{prop}
For $r=s_k<s=s_l$ the transition from $Y_k=x$ to $Y_l$ is the
Askey-Wilson probability measure $K_{r,s}(x,dy)$ of base $q$ with
parameters
\[
 t\sqrt s,\quad -q\sqrt s,\quad
 \sqrt{r/s}\big(x+i\sqrt{1-x^2}\big),\quad
 \sqrt{r/s}\big(x-i\sqrt{1-x^2}\big).
\]
In other words, $\mathbb E_k(f(Y_l))=\int f(y)K_{r,s}(Y_k,dy)$.
\end{prop}
\begin{proof}
Take the Askey-Wilson process of Bryc and Weso{\l}owski \cite{bryc}
with their $(A,B,C,D)=(t,-q,-1,t)$. The products $AC,AD,BC,BD$
are $-t,q,q,-t^3$, and $ABCD=q^2$, so their hypotheses hold.
Since $\eta=1/\sqrt{s_k}$ their marginal parameters at $s_k$ are
$(t/\eta,-q/\eta,-\eta,t\eta)$ as in Theorem~\ref{aw}.

Put
$(b;q)_m=\prod_{j=0}^{m-1}(1-bq^j)$. For the monic polynomials in
the $Y$ variable Theorem~\ref{past} gives the multiplier
\[
 \left(\frac rs\right)^{m/2}
 \frac{(-t^3s;q)_m}{(-t^3r;q)_m},
\]
since $1-ku_a=(1-kt)(1+t s_k q^a)/(1-q^{a+1})$ and
$\sqrt{A_kB_k}=(1-kt)\sqrt{s_k}/((1-t)(M+2))$.
By \cite{bryc} their martingale
polynomial of degree $m$ at time $s$ has leading coefficient
$s^{m/2}/(-t^3s;q)_m$ times a constant independent of $s$. Indeed
the time-dependent factor on the raising term at step $j$ of
their recurrence is $1+t^3s q^j$. Taking the ratio of the leading coefficients
at $r$ and $s$ gives exactly our multiplier. This proves the formula
on polynomials, hence on bounded Borel functions by the monotone
class theorem.
\end{proof}

For example the disk in dimension $M=4$ occurs at the middle time
$s_2=1/t$ on a logarithmic scale. More generally
$s_k s_{M-k}=1/q$. Thus turning the list of coordinates around
corresponds to reflecting the logarithmic clock about its midpoint.
Start the classical chain at time $s_1$ with the law of $Y_1$, use
the above transitions and undo the affine change at each time. Call
the result $\widetilde Q_k$. It has the same time-ordered moments as
our partial sums.
Indeed, in a product of functions of $Q_{k_1},\ldots,Q_{k_n}$ with
$k_1<\ldots<k_n$, condition the last factor on $\mathcal B_{k_{n-1}}$
and repeat. The order here is essential.

Take $M=4$. On the ordinary sphere the pair of partial sums fills a
triangle. For our chain Theorem~\ref{support} gives the intervals
$[0,2/3]$ and $[1/2-1/\sqrt6,1/2+1/\sqrt6]$. Every transition
density is positive throughout the interior of the second interval,
by the product formula. Thus the pair fills a rectangle.
\begin{center}
\begin{tikzpicture}[x=3.7cm,y=3.7cm]
\foreach \u/\name in {0/{Ordinary sphere},1.63/{Askey-Wilson chain}}{
\begin{scope}[shift={(\u,0)}]
\ifdim\u pt=0pt
 \fill[sea!19] (0,0)--(1,1)--(0,1)--cycle;
 \draw[ochre,very thick] (0,1/3)--(1,1);
\else
 \fill[sea!19] (0,.091752) rectangle (2/3,.908248);
 \fill[wine!73] (.5,.091752) rectangle (2/3,.25);
 \draw[ochre,very thick] (0,1/3)--(2/3,7/9);
 \draw[ink!60,dotted] (.5,0)--(.5,.25)--(0,.25);
 \node[below] at (.5,0) {\small $1/2$};
 \node[left] at (0,.25) {\small $1/4$};
\fi
\draw[ink!45] (0,1)--(1,1)--(1,0);
\draw[ink,dashed] (0,0)--(1,1);
\draw[ink] (0,1)--(0,0)--(1,0);
\node[below] at (0,0) {\small $0$};
\node[below] at (1,0) {\small $1$};
\node[left] at (0,1) {\small $1$};
\node[above,ink] at (.5,1.02) {\small \name};
\end{scope}}
\end{tikzpicture}

{\small First sum across, second sum up. Both conditional means
lie on the line $y=(1+2x)/3$.}
\end{center}
In the small colored corner we have $\widetilde Q_1>1/2$ and
$\widetilde Q_2<1/4$. The radius has gone backwards! But surely
$Q_2-Q_1=x_2^2\geq0$. What have we measured?

Let $P=1_{(1/2,1]}(Q_1)$ and $F=1_{[0,1/4)}(Q_2)$. The probability
of the corner is $h_M(PF)=\|FP\|_2^2$. Integrating the 2 Askey-Wilson
densities gives $h_M(P)\simeq0.1421$ and $h_M(PF)\simeq0.001736$.
The ranges cannot share a unit vector, since on it the first square would exceed
the sum of the first 2 squares. Yet the ranges need not be orthogonal.

\section{A bridge made of squares}\label{bridge}

How does a point of the ball acquire its radius? Let us uncover the
coordinates one at a time. On the free sphere in $M$
coordinates put
\[
 Q_k=x_1^2+\ldots+x_k^2,\qquad 0=Q_0\leq Q_1\leq\ldots\leq Q_M=1 .
\]
At each step we add a positive operator of mean $1/M$. We start at
zero and we must arrive at one. Where can we be in between? Here is
the answer given by Theorem~\ref{support} for $M=16$.
\begin{center}
\begin{tikzpicture}[x=.64cm,y=4.05cm]
\foreach \y/\lab in {0/0,.5/{1/2},1/1}{
 \draw[ink!17] (0,\y)--(16,\y);
 \node[left,ink] at (0,\y) {\small $\lab$};}
\foreach \k in {0,4,8,12,16}
 \node[below,ink] at (\k,-.03) {\small $\k$};
\draw[wine,densely dashed] (0,0)--(16,1);
\foreach \k in {1,...,15}{
 \pgfmathsetmacro{\lft}{(\k+1-2*sqrt((\k*(16-\k)-1)/14))/18}
 \pgfmathsetmacro{\rgt}{(\k+1+2*sqrt((\k*(16-\k)-1)/14))/18}
 \draw[sea,line width=2.2pt] (\k,\lft)--(\k,\rgt);}
\foreach \k in {0,...,16}
 \fill[wine] (\k,{\k/16}) circle (1.45pt);
\node[right] at (16.3,-.03) {$k$};
\end{tikzpicture}

{\small The vertical segments give the spectra of $Q_k$. The dots give the means $k/16$.}
\end{center}
The vertical segments first get longer and then get shorter. This is
quite natural. If we have seen all but one coordinate, the uncertainty
about the sum is exactly that of the last square.

How much should we magnify the picture in order to see something as
$M$ grows? By Proposition~\ref{jac} the variance of $Q_k$ is the product
$E_1F_0$ with $N=k$. Thus
\[
 h_M(Q_k)=\frac kM,\qquad
 h_M\left(\left(Q_k-\frac kM\right)^2\right)=
             \frac{k(M-k)}{M^2(M+1)} .
\]
For a single square this gives a standard deviation of order $1/M$.
Halfway across the picture it is of order $1/\sqrt M$. Let us look at both scales, and at what happens in between.

\medskip
\noindent\textbf{The first few steps.}
Put $y_i=\sqrt M\,x_i$. Recall that a centered semicircular family
with covariance $K$ has odd moments zero and even moments
\[
 \tau(S_{i_1}\ldots S_{i_{2l}})=
 \sum_{\pi\in NC_2(2l)}\prod_{\{a,b\}\in\pi}K(i_a,i_b).
\]
Here $NC_2(2l)$ denotes the noncrossing pairings of $2l$ points.
The identity covariance gives freely independent standard semicircular
variables. For one entry the following limit goes back to \cite{int}.
Brannan \cite{brannan} proves joint convergence even in norm for any
fixed family of normalized entries. Here is the moment argument.

\begin{prop}\label{firstsquares}
For fixed $k\geq1$ the first $k$ variables $y_i$ converge jointly in
moments to free standard semicirculars $S_1,\ldots,S_k$. Consequently
\[
 MQ_k\ \longrightarrow\ S_1^2+\ldots+S_k^2
\]
in moments, with the free Poisson law of rate $k$ on the right.
\end{prop}
\begin{proof}
In the integration formula of \cite{int} all row indices are equal.
Thus the coefficient of a pairing $\pi$ for a word of length $2l$ in
the $y_i$ is $M^l$ times a row sum of the inverse Gram matrix. For
fixed $l$ the Gram matrix has diagonal $M^l$ and other entries at
most $M^{l-1}$. After division by $M^l$ we can invert by a geometric
series for large $M$. Our coefficient is therefore
$1+O_l(M^{-1})$, independently of the column indices. The pairing
requires just that the 2 indices on each of its strings coincide.
This proves the first assertion, since the odd moments vanish.

To see the free Poisson moments, expand the $l$-th power of the sum
of squares. Join a noncrossing pairing of $2l$ letters to the adjacent
pairs supplied by the squares. The components give a noncrossing
partition $\rho$ of $l$ places, each such partition occurring once.
Indeed for a block $i_1<\ldots<i_b$ join the right leg of $i_a$ to
the left leg of $i_{a+1}$ cyclically. This gives a noncrossing pairing
recovering the block, and both sets have the same Catalan cardinality.
There are $k$ choices of index per block, independently. We get
\[
 \tau\big((S_1^2+\ldots+S_k^2)^l\big)=
 \sum_{\rho\in NC(l)} k^{|\rho|} ,
\]
where $NC(l)$ denotes all noncrossing partitions. Thus every free
cumulant is $k$, as claimed.
\end{proof}
For instance the first 3 moments are $k,k^2+k,k^3+3k^2+k$. For $k=2$
the support of $MQ_2$ tends to $[3-2\sqrt2,3+2\sqrt2]$. More generally
the endpoints in Theorem~\ref{support}, multiplied by $M$, tend to
$(\sqrt k\pm1)^2$. Even on this small scale we can still see the hole
as soon as we keep 2 coordinates.

\medskip
\noindent\textbf{Listening to many squares.}
In the middle of the picture we must subtract the mean. Here the
sphere relation comes in handy. For any real weights $b_i$ we have
\[
 \sum_i b_i(y_i^2-1)=\sum_i(b_i-\bar b)y_i^2,\qquad
 \bar b=\frac1M\sum_i b_i ,
\]
because $\sum_i y_i^2=M$. Thus we can center the weights instead of
the squares. Write $Z_M(v)=\sum_{i=1}^M v(i)y_i^2$ for a vector $v$
of sum zero. The exact covariance is
\[
 h_M(Z_M(v)Z_M(w))=\frac M{M+1}\langle v,w\rangle .
\]
Indeed $h_M(y_i^4)=2M/(M+1)$, and summing over $j$ in
$h_M(y_i^2y_j^2)$ gives $M$, so the common value for $j\ne i$ is
$M/(M+1)$.

\begin{thm}\label{weights}
Let $v_1,\ldots,v_l\in\mathbb R^M$ depend on $M$, have sum zero and
satisfy
\[
 \max_i |v_a(i)|\to0,\qquad
 \langle v_a,v_b\rangle\to K(a,b)
\]
for all $a,b$. Then the $Z_M(v_a)$ converge jointly in moments to a
centered semicircular family of covariance $K$. We can include any
fixed number of the $y_i$ in this convergence. Their limiting standard
semicirculars are free from the whole family of weighted sums.
\end{thm}
\begin{proof}
Expand a word in the $y_i$ and $Z_M(v_a)$, reserving one place for
each $y_i$ and 2 consecutive places for each square. For even total
length the pairing coefficients are again $1+O(M^{-1})$. We must
now check that we can sum the indices without magnifying the error.

Join the 2 places of each square below the line, and draw the pairing
above. Every component is a cycle of squares or a path between 2
single letters. All indices on one component must be equal. Here are
3 possibilities.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \draw[sea,thick] (0,0) arc(180:0:.6);
 \foreach \x/\i in {0/i,1.2/j}{
  \fill[ink] (\x,0) circle (.045);
  \node[below] at (\x,-.06) {\small $\i$};}
 \node at (.6,-.94) {$\delta_{ij}$};
\end{scope}
\begin{scope}[shift={(4,0)}]
 \draw[sea,thick] (0,0) arc(180:0:.9) (.6,0) arc(180:0:.3);
 \draw[wine,thick] (0,0) arc(180:360:.3) (1.2,0) arc(180:360:.3);
 \foreach \x in {0,.6,1.2,1.8} \fill[ink] (\x,0) circle (.045);
 \node at (.3,-.48) {\small $v$};
 \node at (1.5,-.48) {\small $w$};
 \node at (.9,-.94) {$\langle v,w\rangle$};
\end{scope}
\begin{scope}[shift={(8.4,0)}]
 \draw[sea,thick] (0,0) arc(180:0:.3) (1.2,0) arc(180:0:.3);
 \draw[wine,thick] (.6,0) arc(180:360:.3);
 \foreach \x in {0,.6,1.2,1.8} \fill[ink] (\x,0) circle (.045);
 \node[below] at (0,-.06) {\small $i$};
 \node[below] at (1.8,-.06) {\small $j$};
 \node at (.9,-.48) {\small $v$};
 \node at (.9,-.94) {$\delta_{ij}v(i)$};
\end{scope}
\end{tikzpicture}

{\small The first 2 components can survive. The third tends to zero.}
\end{center}
A cycle of one square gives zero by centering. A cycle of $b\geq2$
squares contributes a sum bounded in absolute value by
\[
 \left|\sum_i v_{a_1}(i)\ldots v_{a_b}(i)\right|
 \leq \|v_{a_1}\|_2\|v_{a_2}\|_2\prod_{j=3}^b\|v_{a_j}\|_\infty .
\]
The bound is uniform and tends to zero for $b>2$. A path has its
index fixed by its endpoints and contributes zero in the limit as
soon as it visits a square.

Thus all contributions are bounded. The survivors are noncrossing
pairings of the original variables, matching letters with letters
and sums with sums. Each has a unique expansion, since 2 matched
squares must use the nested pairing shown in the middle. This is
the semicircular formula with the claimed covariance and zero
mixed covariances. Odd total length gives zero on both sides.
\end{proof}

\medskip
\noindent\textbf{The bridge.}
Let $S(t)$ be a free Brownian motion, that is, a centered semicircular
family with covariance $\min(s,t)$. We can make it return to zero at
time one by subtracting $tS(1)$ at time $t$. The resulting free Brownian
bridge $B(t)=S(t)-tS(1)$ has covariance $\min(s,t)-st$, as in Ortmann \cite{ort}.

\begin{thm}\label{twoscales}
Let $L=L(M)$ tend to infinity with $L/M\to0$. On $[0,1]$ put
\[
 B_M(t)=\frac{MQ_{[Mt]}-[Mt]}{\sqrt M},
 \qquad
 D_M(t)=\frac{MQ_{[Lt]}-[Lt]}{\sqrt L}.
\]
In joint moments at finitely many times, $B_M$ tends to a free Brownian
bridge and $D_M$ to a free Brownian motion. These 2 limiting families
and the limiting coordinates of Proposition~\ref{firstsquares} are
mutually free.
\end{thm}
\begin{proof}
For $H=M,L$ the weights at time $t$ are
\[
 v_{H,t}(i)=\frac1{\sqrt H}
 \left(1_{\{i\leq[Ht]\}}-\frac{[Ht]}{M}\right).
\]
They have sum zero and largest absolute value at most $1/\sqrt H$.
At times $s,t$ with $a=[Hs]$ and $b=[Ht]$
their scalar product is
\[
 \frac{\min(a,b)}H-\frac{ab}{HM}.
\]
The second term tends to $st$ for $H=M$ and to zero for $H=L$.
For the mixed product take $a=[Ms]$, $b=[Lt]$.
Both $\min(a,b)$ and $ab/M$ lie in $[0,L]$. Dividing their difference
by $\sqrt{ML}$ gives a bound $\sqrt{L/M}$ in absolute value.
Theorem~\ref{weights} applies.
\end{proof}
Thus near the left end of the picture we can see a whole Brownian
motion inside the bridge. We can also measure the failure of 2 partial
sums to commute. For $0<s<t<1$ we get
\[
 \lim_{M\to\infty}\|[B_M(s),B_M(t)]\|_2^2=2s(t-s)(1-t).
\]
Indeed for $A=B(s)$ and $C=B(t)$ the difference
$\tau(A^2C^2)-\tau(ACAC)$ is $s(1-s)t(1-t)-s^2(1-t)^2$ by the 2
noncrossing pairings. Twice this difference gives the formula.

At a single time $0<t<1$ the endpoints in Theorem~\ref{support}, centered and
rescaled for $B_M$, tend to $\pm2\sqrt{t(1-t)}$. The corresponding
limits for $D_M$ are $\pm2\sqrt t$. Thus we have convergence of
polynomial norms at each time. This also works for several times
and both scales together.

A tiny atom of mass $1/M$ sitting far away from the rest of the law
can disappear in every fixed moment and still govern the norms. How
do we rule out such a phenomenon for polynomials in the whole walk?

\begin{thm}
The joint convergence in Theorem~\ref{twoscales} holds also for the
norms of all noncommutative polynomials in the reduced algebras.
This holds for every finite choice of times.
\end{thm}
\begin{proof}
First fix the times and call the 2 evaluations $Y_M,Y$, with $d$ the
degree of the polynomial. We use Brannan's uniform rapid decay estimate
\cite{brannan}. A polynomial of degree at
most $k$ in the entries of $O_M^+$ has norm at most $C(k+1)^{3/2}$
times its $2$-norm, with $C$ independent of $M\geq3$. Indeed the
homogeneous bounds are $C(l+1)$, and we sum up to $k$ by
Cauchy-Schwarz. Apply this to
$(Y_M^*Y_M)^m$ to obtain
\[
 \|Y_M\|_{4m}\leq\|Y_M\|\leq
 \big(C(4dm+1)^{3/2}\big)^{1/(2m)}\|Y_M\|_{4m}.
\]
The moment result gives convergence of the $4m$-norms for each $m$.
Letting $m\to\infty$ proves the assertion at the chosen times.

\end{proof}
There is a useful addition. For each fixed polynomial the convergence
of norms is uniform over all choices of times in $[0,1]$. To see this,
for $s\leq t$ and $H=M,L$ put $k=[Ht]-[Hs]$.
By permutation symmetry the increment $\Delta$ at this scale uses a
block of $k$ squares. By the variance formula at the start we have
\[
 \|\Delta\|_2^2=\frac{k(M-k)}{H(M+1)}\leq t-s+1/H .
\]
Rapid decay at degree $2$ bounds the operator norm by
$3^{3/2}C\sqrt{t-s+1/H}$. In particular the processes are uniformly
bounded, as are the $y_i$ by the same estimate at degree one.
Telescoping products gives the same modulus up to a constant depending
on the polynomial. Both limiting processes are norm continuous since
their increments are semicircular of variance at most $t-s$.
Approximating all times by a finite mesh proves uniform convergence.

\section{Heat and the Dirichlet problem}\label{ballheat}

Suppose our thermometer on a projected ball reads just the squared
distance $Q$ from the origin. Given its value now, can we predict its
distribution an hour from now? Let us heat the free sphere in $M=N+j$
coordinates and keep the first $N$ coordinates under observation.
We use the intrinsic heat of \cite{magic}, with the clock chosen
so that $T_s x_i=e^{-s}x_i$.

For a sphere with $D$ coordinates these are unital completely
positive maps on the reduced sphere algebra. They preserve the trace
and act on the harmonics of degree $k$ by
$e^{-s\lambda_k(D)}$. One can find $\lambda_k(D)$ by taking the
orthogonal polynomial of degree $k$ for a single coordinate, normalizing
its value at $1$ to be $1$ and taking its derivative there.
Thus the speed assigned to a pattern depends only on its harmonic
degree. All coordinates cool at the same rate. The products
$x_i x_j$ with $i\ne j$ have a common rate of their own. In particular
\[
 \lambda_0(D)=0,\qquad \lambda_1(D)=1,\qquad
 \lambda_2(D)=\frac{2D}{D-1},\qquad \lambda_3(D)=\frac{3D+1}{D-1}.
\]
For higher degrees it is convenient to use the gaps
$g_k=\lambda_{k+1}(D)-\lambda_k(D)$. With $D=2\cosh(2v)$ we have
by \cite{magic}
\[
 g_0=1,\qquad g_{2l-1}=g_{2l}=\frac{\tanh((2l+1)v)}{\tanh v}
 \qquad(l\geq1),
\]
where the quotient at $D=2$ means $2l+1$. Thus $\lambda_k(D)\geq k$.

For example, the monic quadratic and cubic polynomials of one
coordinate are
\[
 R_2(x)=x^2-\frac1D,\qquad
 R_3(x)=x^3-\frac2{D+1}x .
\]
Indeed the projection of $x^3$ onto $x$ uses the ratio of the fourth
and second moments, and the other coefficients follow by symmetry.
Dividing $R_k'(1)$ by $R_k(1)$ gives just the numbers above. Notice
that for $D>2$ the point $1$ is outside the spectrum of the coordinate
in the reduced sphere. We can still evaluate a polynomial and its
derivative there. At $D=4$ the single coordinate has spectrum
$[-\sqrt{2/3},\sqrt{2/3}]$. The normalization of the clock still
uses the north pole of the universal sphere, where that coordinate
takes the value one.

Heat preserves the algebra of the visible coordinates \cite{magic}. Indeed take
a word in these coordinates and project it onto its highest harmonic
degree. In the Jones-Wenzl formula a cap tests equality of 2 letters.
On the output side an innermost cup disappears by $\sum_{i=1}^M x_i^2=1$.
What remains besides the original word is a combination of shorter
words in visible letters. Repeating the operation separates all the
harmonic components without introducing a missing coordinate.
This proves the assertion for polynomials, and contractivity gives
it on their norm closure.

Can we now keep just the reading of $Q$? Rotation invariance alone
is of little help. In the von Neumann algebra the fixed algebra can
itself be a free group factor, for instance for $2\leq N\leq10^{-9}M$
by \cite{aspects}.

\begin{thm}\label{radiuskernel}
Let $M=N+j>2$ and let $\nu$ be the law of $Q$ on its support $I$
from Theorem~\ref{support}. Projected heat preserves $C^*(Q)=C(I)$ and
\[
 T_s P_m(Q)=e^{-s\lambda_{2m}(M)}P_m(Q).
\]
Writing $p_m=P_m/\|P_m\|_{L^2(\nu)}$, its transition density relative
to $\nu$ is
\[
 K_s(a,b)=\sum_{m=0}^\infty e^{-s\lambda_{2m}(M)}p_m(a)p_m(b).
\]
For every $s>0$ this function is real analytic and strictly positive
on the entire square $I\times I$, including its edges.
\end{thm}
\begin{proof}
Proposition~\ref{jac} places $P_m(Q)$ in degree $2m$ of the sphere.
This gives the first formula and preservation of $C(I)$ by polynomial
approximation. Orthogonality gives the kernel formula on polynomials.

To justify the series, rescale $I$ to $[-1,1]$. By Theorem~\ref{aw}
the density in this variable is bounded below by a positive constant
times $\sqrt{1-y^2}$. Indeed in the angular formula the first numerator
factor contributes $|1-e^{2i\theta}|^2=4\sin^2\theta$, the remaining
numerator product is bounded away from zero, and the denominator
product is bounded above. Changing to $y=\cos\theta$ removes one
factor $\sin\theta$.

Consequently the rescaled $p_m$ have bounded norms for the semicircle
measure on $[-1,1]$. Expand each in the orthonormal Chebyshev polynomials
of the second kind. The sum of the squares of its coefficients is
bounded independently of $m$. At $y=(z+z^{-1})/2$ the polynomial of
degree $l$ in this basis is $z^l+z^{l-2}+\ldots+z^{-l}$. Thus for
$R^{-1}\leq|z|\leq R$ with $R>1$, Cauchy-Schwarz bounds the rescaled
$p_m$ by $C(m+1)^{3/2}R^m$. Choosing $1<R<e^s$ proves normal
convergence in a complex neighborhood of the square, since
$\lambda_{2m}(M)\geq2m$.

We now have $T_s f(a)=\int_I K_s(a,b)f(b)\,d\nu(b)$ for all continuous
$f$. Positivity of $T_s$ and full support of $\nu$ give $K_s\geq0$.
For fixed $a$, the function $K_{s/2}(a,\cdot)$ has integral one,
so by analyticity it has only finitely many zeros in $I$. By symmetry
and the semigroup law,
\[
 K_s(a,b)=\int_I K_{s/2}(a,z)K_{s/2}(b,z)\,d\nu(z)>0 .
\]
This proves the strict assertion even when $a$ or $b$ is an endpoint.
\end{proof}
The latitude kernel of \cite{magic} can have moving atoms when we
start outside the reduced spectrum. Here we stay on the support of
$Q$, all the way to its edges. Here is what we see when we
start at $Q=1/2$ on the disk with $N=j=2$. We plot the density
relative to equilibrium, so the final horizontal line has height one.
\begin{center}
\begin{tikzpicture}[x=5cm,y=1.36cm]
\foreach \x in {-1,-.5,0,.5,1}
 \draw[ink!14] (\x,0)--(\x,2.85);
\foreach \y in {0,1,2}{
 \draw[ink!18] (-1,\y)--(1,\y);
 \node[left,ink] at (-1,\y) {\small $\y$};}
\draw[ink!65] (-1,2.85)--(-1,0)--(1,0);
\draw[ink,densely dashed] (-1,1)--(1,1);
\foreach \x/\lab in {-1/{-1},-.5/{-1/2},0/0,.5/{1/2},1/1}
 \node[below,ink] at (\x,0) {\small $\lab$};
\foreach \side in {-1,1}{
\begin{scope}[xscale=\side]
\draw[wine,line width=1.1pt] plot[smooth] coordinates {
(0,2.71968) (.05,2.63395) (.10,2.40571) (.15,2.10043) (.20,1.78098)
(.25,1.48655) (.30,1.23330) (.35,1.02323) (.40,.85190) (.45,.71297)
(.50,.60022) (.55,.50829) (.60,.43286) (.65,.37052) (.70,.31859)
(.75,.27501) (.80,.23816) (.85,.20678) (.90,.17989) (.95,.15668) (1,.13655)};
\draw[ochre,line width=1.1pt] plot[smooth] coordinates {
(0,1.47146) (.05,1.46414) (.10,1.44256) (.15,1.40783) (.20,1.36163)
(.25,1.30603) (.30,1.24330) (.35,1.17566) (.40,1.10519) (.45,1.03369)
(.50,.96264) (.55,.89320) (.60,.82624) (.65,.76233) (.70,.70185)
(.75,.64499) (.80,.59181) (.85,.54226) (.90,.49623) (.95,.45357) (1,.41409)};
\draw[sea,line width=1.1pt] plot[smooth] coordinates {
(0,1.03179) (.10,1.03069) (.20,1.02741) (.30,1.02197) (.40,1.01441)
(.50,1.00479) (.60,.99319) (.70,.97968) (.80,.96436) (.90,.94734) (1,.92874)};
\end{scope}}
\foreach \y/\col/\lab in {2.45/wine/0.08,1.94/ochre/0.20,1.43/sea/0.60}{
 \draw[\col,line width=1.2pt] (1.07,\y)--(1.20,\y);
 \node[right] at (1.22,\y) {\small $s=\lab$};}
\end{tikzpicture}

{\small The horizontal variable is $\sqrt6(Q-1/2)$. The dashed line is equilibrium.}
\end{center}
Let us follow the mean first. Start at $a\in I$ and let $Q_s$ have law
$K_s(a,b)\,d\nu(b)$ at time $s$. We recover the mean of \cite{magic}
by applying heat to $P_1(Q)=Q-N/M$, namely
\[
 E_a(Q_s)=\frac NM+e^{-2Ms/(M-1)}\left(a-\frac NM\right).
\]
At the midpoint of our disk this gives $1/2$ at all times. How fast
can the reading move away from its mean?

\begin{prop}\label{diskjump}
For $N=j=2$ start at $Q_0=1/2$ and put $Y_s=Q_s-1/2$. Then
\[
 E(Y_s^2)=\frac{1-e^{-200s/33}}{20},\qquad
 E(Y_s^4)=\frac{310}{23001}s+O(s^2)
\]
as $s\to0$, with the first formula exact for all $s\geq0$. The
probability of $|Y_s|>1/6$ is bounded above and below by positive
multiples of $s$ for all sufficiently small $s>0$.
\end{prop}
\begin{proof}
Put $Y=Q-1/2$. The centered recurrence of Proposition~\ref{jac} starts with
\[
 b_1=\frac1{20},\qquad b_2=\frac4{95},\qquad b_3=\frac{225}{5396}.
\]
Using $P_2=Y^2-b_1$ and $P_4=Y^4-(b_1+b_2+b_3)Y^2+b_1b_3$, heat at $Y=0$ gives
\[
 E(Y_s^4)=(b_1+b_2+b_3)E(Y_s^2)-b_1b_3(1-e^{-s\lambda_8(4)}),
 \qquad E(Y_s^2)=b_1(1-e^{-s\lambda_4(4)}).
\]
The gap formula gives $\lambda_4(4)=200/33$ and
$\lambda_8(4)=895888/69003$, yielding the stated expansions.
Now $|Y_s|\leq1/\sqrt6$, so
\[
 36E(Y_s^4)-E(Y_s^2)\leq P(|Y_s|>1/6)\leq36E(Y_s^2).
\]
The lower bound has derivative $4190/23001>0$ at zero.
\end{proof}
The first 2 derivatives of $Y^4$ vanish at zero, yet its mean has a
positive initial slope. How far can we jump at this speed?

\begin{thm}\label{jumprate}
For $M=N+j>2$ there is a real analytic $R\geq0$ on $I\times I$ such that
as $s\downarrow0$
\[
 \frac{(b-a)^2}{s}K_s(a,b)\,d\nu(b)\ \longrightarrow\ R(a,b)\,d\nu(b)
\]
weakly, uniformly in $a\in I$ against each continuous test function.
In particular
\[
 \lim_{s\downarrow0}\frac{P_a(Q_s\in U)}s
 =\int_U\frac{R(a,b)}{(b-a)^2}\,d\nu(b)>0
\]
for every interval $U\subset I$ of positive length at positive distance from $a$.
\end{thm}
\begin{proof}
In the basis $p_m$ let $J$ represent multiplication by $Q$ and
$\Lambda$ be diagonal with $\Lambda_m=\lambda_{2m}(M)$. For a polynomial
$f$, the finite sum $T_s((Q-a)^2 f)(a)$ vanishes at $s=0$.
Its derivative there is $(Cf)(a)$, uniformly in $a$, where
\[
 C=2J\Lambda J-J^2\Lambda-\Lambda J^2,\qquad
 C_{mn}=\sum_i J_{mi}J_{in}(2\Lambda_i-\Lambda_m-\Lambda_n).
\]
Here is the useful cancellation. The 3 diagonals of $J$ approach
constants exponentially fast, by the formulas for $E_m,F_m$.
The gaps of $\Lambda$ do the same by the hyperbolic tangent formula.
If the diagonals were constant and $\Lambda_m$ affine, the terms
for $i$ and $m+n-i$ would cancel away from the first rows.
Only differences over at most $2$ steps occur. Thus all $5$ diagonals
of $C$ decay exponentially. By the estimate in the proof of
Theorem~\ref{radiuskernel} the series
\[
 R(a,b)=\sum_{m,n\geq0} C_{mn}p_m(a)p_n(b)
\]
converges normally on a complex neighborhood of the square.
This proves convergence on polynomials. Testing on $1$ bounds the
masses uniformly. Approximation and full support now give weak
convergence and $R\geq0$.

To check strictness put $z=a-N/M$. Using $P_2$ as in
Section~\ref{markov}, the mass is
$(2\Lambda_1-\Lambda_2)z^2+(\Lambda_2-\Lambda_1)D_N z+\Lambda_2 V_N$.
Substitution gives
\[
 \int_I R(a,b)\,d\nu(b)=
 \frac{2\big[M(M-1)a(1-a)+N(j-1)(1-a)+j(N-1)a\big]}
 {(M-1)(M^2-M-1)} .
\]
This is positive since $0\in I$ requires $N=1$ and $1\in I$ requires $j=1$.
Thus $R(a,\cdot)$ cannot vanish on an interval. We can divide away from
$a$ and restrict to $U$ since $\nu$ has no atoms.
\end{proof}
For instance on the disk, starting at $1/2$, the mass is $10/33$.
Integrating over $|b-1/2|>1/6$ after division gives a jump rate of
about $2.54731$. The threshold $1/6$ can be replaced by any number
strictly between $0$ and $1/\sqrt6$, with a positive rate each time.

We can even read off the generator $G$ of the heat semigroup. For $f\in C^2(I)$ we have
\[
 Gf(a)=\lambda_2(M)\left(\frac NM-a\right)f'(a)
 +\int_I\frac{f(b)-f(a)-(b-a)f'(a)}{(b-a)^2}R(a,b)\,d\nu(b).
\]
Indeed the linear term uses the mean. The quotient extends continuously
across the diagonal, so the remaining limit is uniform by approximating
the quotient by polynomials in $a,b$. There is no atom on the diagonal
to contribute a second derivative.

\medskip
\noindent\textbf{The Dirichlet problem.}
Let us paint a pattern on the circumference and wait for the temperature
inside the disk to settle. We had better change volumes first. Our
projected disk stops short of the circumference!

We recall the radial Dirichlet problem and its solution from \cite{magic}.
Write $A$ for the reduced algebra of $S^{N-1}_+$, $N\geq2$, with trace
$h_N$ and angular Laplacian $L$ of eigenvalues $\lambda_k(N)$.
The coordinates $x_i(r)=r u_i$ generate the algebra
\[
 B=\{F\in C([0,1],A)\mid F(0)\in\mathbb C1\}.
\]
Indeed $\sqrt Q$ gives $r$, and away from zero we can divide by $r$
to recover the angular variables. The energy in polar coordinates is
\[
 \mathcal E(F)=N\int_0^1\left(\|F'(r)\|_2^2+
 \frac{N-1}{r^2}\|L^{1/2}F(r)\|_2^2\right)r^{N-1}\,dr .
\]
On a harmonic $f_k$ of degree $k$ the equation for $v(r)f_k$ is
$r^2v''+(N-1)rv'=(N-1)\lambda_k(N)v$. Boundedness at the center
and $v(1)=1$ select the power
\[
 Hf_k(r)=r^{\alpha_k}f_k,\qquad
 \alpha_k=\sqrt{\frac{(N-2)^2}{4}+(N-1)\lambda_k(N)}-\frac{N-2}{2}.
\]
As proved in \cite{magic}, subordination to angular heat gives a
unital completely positive harmonic extension $H:A\to B$, unique
with the prescribed boundary values. It minimizes energy for finite
sums of harmonics. For $\|f_k\|_2=1$ the minimum is $N\alpha_k$,
and the outward derivative is $\alpha_k f_k$.

We have $\alpha_0=0$, $\alpha_1=1$ and $\alpha_2=2$. Thus
\[
 H(u_i)=x_i,\qquad H(u_i u_l)=x_i x_l+\frac{\delta_{il}}N(1-Q).
\]
Already $u_1u_2u_1$ is more interesting. Both adjacent contractions
vanish, so the word is harmonic. It is nonzero since each coordinate
has trivial kernel by its law. We get
\[
 H(u_1u_2u_1)(r)=r^{\alpha_3}u_1u_2u_1,\qquad
 \alpha_3=\frac{\sqrt{N^2+8N+8}-N+2}{2}.
\]
On the disk the exponent is $\sqrt7$. No polynomial in the $x_i$
can do this, since applying a linear functional nonzero on the word
would express a fractional power of $r$ as a polynomial.

How much energy do we waste by using the ordinary degree instead?

\begin{prop}
For a harmonic $f_k$ of degree $k>0$ with $\|f_k\|_2=1$ we have
\[
 \mathcal E(r^k f_k)-\mathcal E(Hf_k)=
 \frac{N(k-\alpha_k)^2}{2k+N-2}.
\]
For $N>2$ the ratio $\mathcal E(r^k f_k)/\mathcal E(Hf_k)$ grows
as a positive constant times $\sqrt k$.
\end{prop}
\begin{proof}
Direct integration gives
\[
 \mathcal E(r^k f_k)=N\frac{k^2+\alpha_k(\alpha_k+N-2)}{2k+N-2}.
\]
Subtracting $N\alpha_k$ gives the square. For $N>2$ the spherical
gaps tend to $c=\sqrt{(N+2)/(N-2)}$, whence
$\alpha_k\sim\sqrt{(N-1)ck}$ as in \cite{magic}.
The ratio is therefore asymptotic to $\sqrt k/(2\sqrt{(N-1)c})$.
\end{proof}
All this uses the central radius of the radial completion. Can we
extend even the coordinates by a completely positive unital map
on the universal ball?

\section{Back to the boundary}\label{boundary}

We can turn any point of a free ball into a point of a free sphere
by adding one coordinate. What if we insist on keeping the number of
coordinates fixed? For an ordinary ball this is easy. Every point
$x=ru$ with $u$ on the unit sphere is a mixture of the 2 ends of
a diameter. Indeed we have
\[
 x=\frac{1+r}{2}\,u+\frac{1-r}{2}\,(-u).
\]
In matrix language, $x_i$ is the compression of $diag(u_i,-u_i)$
to the unit vector with entries $\sqrt{(1+r)/2},\sqrt{(1-r)/2}$,
the same vector for every $i$.

Let $A_1,\ldots,A_N$ now be self-adjoint matrices of size $n$.
Put $D=1-\sum_i A_i^2\geq0$. The corresponding question asks for
a larger space and self-adjoint operators
\[
 Y_i=\begin{pmatrix}A_i&B_i\\B_i^*&C_i\end{pmatrix},
 \qquad \sum_iY_i^2=1 .
\]
How much must we shrink $A$ if the $Y_i$ must commute? The sharp
factor is $1/\sqrt N$. For background see Davidson et al. \cite{ddss},
Helton et al. \cite{hkms} and Passer, Shalit and Solel \cite{pss}.
Indeed give the points $\pm e_i$ the positive matrix weights
$(A_i)_\pm/\sqrt N$. Their sum is at most one since
$(\sum_i|A_i|)^2\leq N\sum_i A_i^2$. Split the remainder equally
between 2 antipodes and use Stinespring dilation.

For sharpness take anticommuting symmetries $G_i$, for example
tensor products with $i-1$ Pauli signs $\sigma_z$ followed by
$\sigma_x$ and then identities. On the ordinary sphere
$\|\sum_i u_i\otimes\bar G_i\|=1$ by squaring. But at
$A_i=G_i/\sqrt N$ the sum has eigenvalue $\sqrt N$ on
$\sum_a e_a\otimes e_a$. Compression cannot increase the norm.

What if we drop commutativity?
A point lies on the Arveson boundary of the ball if even the weaker
requirement $\sum_iY_i^2\leq1$ forces every $B_i$ to vanish.
This can happen with $D\ne0$. In 2 coordinates this is the wild
disk studied by Evert, Helton, Klep and McCullough \cite{wild}.
We recall the criterion of Evert and Passer \cite{ball}.

\begin{prop}
Write $V=\ker D$ and $W=V^\perp$. A matrix point belongs to the
Arveson boundary exactly when the map
\[
 W^{\oplus N}\to V,\qquad
 (b_1,\ldots,b_N)\to P_V\sum_i A_i b_i
\]
is injective. In particular $n\geq(N+1)rank(D)$ at such a point.
\end{prop}
\begin{proof}
The upper left corner of the larger defect gives
$\sum_i B_iB_i^*\leq D$, so each $B_i$ takes values in $W$.
That corner vanishes on $V$, so positivity makes the off-diagonal
corner vanish after projection onto $V$. This gives
$P_V\sum_i A_iB_i=0$. Injectivity forces $B_i=0$ for every $i$.

Conversely, take a nonzero tuple in the kernel and adjoin a single
dimension with $B_i=\varepsilon b_i$ and $C_i=0$. The new defect
vanishes on $V$ and at $\varepsilon=0$ is strictly positive on
$W\oplus\mathbb C$. This persists for small $\varepsilon>0$, giving
a nontrivial dilation in the ball. Comparing dimensions gives the bound.
\end{proof}
The bound is attained by a star. Each edge carries one coordinate.
Each leaf also has a loop in the color of the preceding edge.
\begin{center}
\begin{tikzpicture}
\foreach \x/\n in {0/2,4.7/3,9.4/4}{
 \begin{scope}[shift={(\x,0)}]
 \foreach \i in {1,...,\n}{
  \pgfmathsetmacro{\ang}{90+360*(\i-1)/\n+(\n==2?90:0)+(\n==4?45:0)}
  \pgfmathtruncatemacro{\prev}{mod(\i+\n-2,\n)+1}
  \def\edgecolor{\ifcase\i ink\or sea\or wine\or ochre\or ink\fi}
  \def\loopcolor{\ifcase\prev ink\or sea\or wine\or ochre\or ink\fi}
  \draw[color=\edgecolor,line width=1.5pt] (0,0)--(\ang:1.04);
  \draw[color=\loopcolor,line width=1.3pt] (\ang:1.04)
     .. controls (\ang-18:1.86) and (\ang+18:1.86) .. (\ang:1.04);
  \filldraw[fill=white,draw=ink] (\ang:1.04) circle (.17);
  \node at (\ang:1.04) {\scriptsize $\i$};}
 \fill[ink] (0,0) circle (.18);
 \node[white] at (0,0) {\scriptsize $0$};
 \node at (0,-1.62) {\small $N=\n$};
 \end{scope}}
\end{tikzpicture}

{\small At each leaf the squares of the edge and loop weights add up to one.}
\end{center}
For example, give every edge weight $a$ and each loop weight
$\sqrt{1-a^2}$, where $0<a<1/\sqrt N$. Then the defect is
$(1-Na^2)e_{00}$, and the $A_i$ carry the central vector to
$a e_i$. The criterion applies. For $N=2$ this gives the example
from \cite{magic}. Allowing matrix weights gives a little more.

\begin{thm}
For every $N\geq2$ and $r\geq1$ there is an irreducible Arveson
boundary point with defect of rank $r$ in size $(N+1)r$.
This is the smallest possible size for that rank.
\end{thm}
\begin{proof}
Put a copy of $\mathbb C^r$ at each vertex. Choose positive invertible
matrices $W_i$ generating $M_r(\mathbb C)$, scaled so that
$\sum_i W_i^2<1$. For instance take a diagonal matrix with distinct
positive entries, the identity plus the all-ones matrix, and identities
for the remaining matrices, before scaling.

Let $A_i$ exchange the center and leaf $i$ with weight $W_i$, act
on the next leaf $k$ cyclically with weight $(1-W_k^2)^{1/2}$ and
vanish elsewhere. The defect is invertible on the center and zero
on every leaf. The map in the criterion is the direct sum of the
$W_i$, so it is injective. The support projection $P$ of the defect
belongs to the generated algebra. Its corner contains all $PA_i^2P=W_i^2$
and hence the full matrix algebra at the center. The invertible edges $A_iP$
then give every block between the center and a leaf. Products and
adjoints give all matrix blocks.
\end{proof}
A sphere dilation would split off this point, forcing its defect to
vanish. Thus for $N\geq2$ no unital completely positive map from the
universal sphere algebra to the universal ball algebra can send $u_i$
to $x_i$. Indeed evaluation at the star followed by Stinespring
dilation would do just that. For $N=2$ this is the obstruction of
\cite{magic}.

Why does the harmonic extension escape this argument? Take the
scalar weights again. At its center $Q$ has value $Na^2$ and at a leaf it has value one.
Since $A_i e_0=a e_i$, we have
\[
 [Q,A_i]e_0=a(1-Na^2)e_i .
\]
Thus the star disappears on the radial ball, where the radius is central \cite{magic}.

How far must we shrink the ball for such a map to exist? Let $c_N$
be the supremum of the numbers $c\in[0,1]$ for which a unital completely
positive map $C(S^{N-1}_+)\to C(B^N_+)$ sends $u_i$ to $c x_i$ for
every $i$. For the interval we have $c_1=1$, by linear interpolation
between the 2 endpoints.

We can always dilate the coordinates separately. Indeed every
self-adjoint contraction $T$ gives a symmetry
\[
 S(T)=\begin{pmatrix}T&\sqrt{1-T^2}\\ \sqrt{1-T^2}&-T\end{pmatrix}.
\]
Compressing the sphere point $(S(x_i)/\sqrt N)_i$ gives
$c_N\geq1/\sqrt N$, the same bound as for commuting dilations.
To do better in large dimension we can leave most of the coordinates alone.

\begin{thm}
For $N\geq2$ we have
\[
 \frac{N-1}{N}\leq c_N\leq\left(1+\frac1{16N^2}\right)^{-1/2}.
\]
In particular $c_N$ tends to $1$ without ever reaching it.
\end{thm}
\begin{proof}
Replace $x_k$ by $\pm(1-\sum_{i\ne k}x_i^2)^{1/2}$, leaving the
others alone. Average the $2N$ resulting homomorphisms. Each coordinate
survives $N-1$ times out of $N$, since the signs cancel at its turn.

For the other bound take the star with edge weight $a=1/\sqrt{2N}$
and loop weight $b=\sqrt{1-a^2}$. For any admissible $c$, Stinespring
dilation gives sphere coordinates
\[
 Y_i=\begin{pmatrix}cA_i&R_i^*\\R_i&C_i\end{pmatrix}.
\]
Reading the diagonal blocks of the sphere relation at the center and
the leaves gives
\[
 \sum_i\|R_i e_0\|^2=1-c^2/2,\qquad
 \sum_i\|R_i e_k\|^2=1-c^2\quad(1\leq k\leq N),\qquad \sum_i C_i^2\leq1 .
\]
At leaf $k$ the lower left block gives, counting leaves cyclically,
\[
 ca R_k e_0=-cb R_{k-1}e_k-\sum_i C_iR_i e_k .
\]
The row $(C_1,\ldots,C_N)$ is contractive, so the right hand side has
norm at most $(1+cb)\sqrt{1-c^2}$. Squaring and summing over the leaves
gives $c^2/(4N)\leq c^2a^2(1-c^2/2)\leq4N(1-c^2)$, as claimed.
\end{proof}
For the disk we can do better by giving the coordinates unequal
weights, then exchanging their roles.

\begin{thm}
For the free disk we have $c_2\geq\sqrt{27/40}$ by using just $2$
pairs of symmetries.
\end{thm}
\begin{proof}
Write $x,y$ for the disk coordinates. Put $a=2/\sqrt5$, $b=1/\sqrt5$
and $c=\sqrt{27/40}$. To distribute the unit between the 2 maps put
\[
 P=\frac12+\frac38(x^2-y^2),\qquad 1-P=\frac12+\frac38(y^2-x^2).
\]
We have $P\geq L(x)$ and $P\geq H(y)$, where
\[
 L(t)=\frac18+\frac34t^2,\qquad H(t)=\frac12-\frac38t^2.
\]
Indeed the respective differences are $3(1-x^2-y^2)/8$ and $3x^2/8$.
We chose the weights so that
\[
 aL(t)+bH(t)=\frac{6+9t^2}{8\sqrt5}\geq c|t|
\]
by the arithmetic-geometric mean inequality. Thus $f(t)=ct/(aL(t)+bH(t))$
takes values in $[-1,1]$. The operators
\[
 T=P^{-1/2}L(x)f(x)P^{-1/2},\qquad U=P^{-1/2}H(y)f(y)P^{-1/2}
\]
are self-adjoint contractions by the 2 order inequalities above.

Since $a^2+b^2=1$, the pair $(aS(T),bS(U))$ represents the free
circle. Compress to the upper left corner and multiply on both sides
by $\sqrt P$. This completely positive map sends the unit to $P$ and
the coordinates to $aL(x)f(x),bH(y)f(y)$. Add the map obtained by
exchanging both the input coordinates and $x,y$. The units add to
one, and the coordinates add to $cx,cy$ by the choice of $f$.
\end{proof}
We are left with a question already in the plane. What is the exact
value of $c_2$? More generally, how fast does $1-c_N$ tend to zero?

\end{document}